\pdfoutput=1
\documentclass[11pt,letterpaper]{article}
\usepackage{researchpreprint}
\RequirePackage{amsmath,amssymb,graphicx,booktabs,microtype,xcolor}
\newcommand{\preprinttitle}[3]{%
  \begingroup\centering
  {\LARGE\rmfamily\bfseries\color{ResearchInk}#1\par}
  \vspace{6pt}{\large #2\par}
  \vspace{2pt}{\small #3\par}
  \vspace{6pt}
  \endgroup}
\usepackage{mathtools,amsthm,array,tabularx}
\hypersetup{
  pdftitle={Superlinear Wire Lower Bounds for Meta-Complexity Problems Against Shared Depth-Three Threshold and Depth-Four Majority Circuits},
  pdfauthor={Zachary A. Hampton and Bilal Khan}
}

\newcommand{\idunderscore}{\textunderscore\penalty0\hskip0pt\relax}
\DeclareRobustCommand{\id}[1]{{\ttfamily\let\_\idunderscore #1}}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\F}{\mathbb{F}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}

\newcommand{\E}{\mathbb{E}}
\newcommand{\Prb}{\Pr}
\newcommand{\Bit}{\mathbb{F}_2}
\newcommand{\THR}{\mathrm{THR}}
\newcommand{\MAJ}{\mathrm{MAJ}}
\newcommand{\Vote}{\mathrm{Vote}}
\newcommand{\TC}{\mathsf{TC}^0}
\newcommand{\AC}{\mathsf{AC}^0}
\newcommand{\classP}{\mathsf{P}}
\newcommand{\classNP}{\mathsf{NP}}
\newcommand{\classE}{\mathsf{E}}
\newcommand{\classEXP}{\mathsf{EXP}}
\newcommand{\Ppoly}{\mathsf{P}/\mathsf{poly}}
\newcommand{\GapMCSP}{\mathrm{GapMCSP}}
\newcommand{\GapMKtP}{\mathrm{GapMKtP}}
\newcommand{\GapMKTP}{\mathrm{GapMKTP}}
\newcommand{\GapMFSP}{\mathrm{GapMFSP}}
\newcommand{\MCSP}{\mathrm{MCSP}}
\newcommand{\MKtP}{\mathrm{MKtP}}
\newcommand{\MKTP}{\mathrm{MKTP}}
\newcommand{\MFSP}{\mathrm{MFSP}}
\newcommand{\sgn}{\operatorname{sign}}
\newcommand{\val}{\operatorname{val}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\uses}{\operatorname{uses}}
\newcommand{\wires}{\operatorname{wires}}
\newcommand{\mass}{\operatorname{mass}}

\newcommand{\supp}{\operatorname{supp}}
\newcommand{\polylog}{\operatorname{polylog}}
\newcommand{\wtO}{\widetilde{O}}
\newcommand{\sinc}{\operatorname{sinc}}

\begin{document}

\preprinttitle{Superlinear Wire Lower Bounds for Meta-Complexity\\
Problems Against Shared Depth-Three Threshold\\
and Depth-Four Majority Circuits}
  {Zachary A. Hampton and Bilal Khan}
  {School of Computer Science and Engineering, California State University, San Bernardino\\
   \{Zachary.Hampton, Bilal.Khan\}@csusb.edu}

\begin{abstract}
Let $N=2^m$ be the truth-table length and fix rationals $\delta\ge 0$ and $\gamma>0$. We prove that a shared, nonuniform depth-three real threshold circuit ($\mathrm{THR}^3$) with one output solving $\mathrm{GapMCSP}[m^5,\lceil N^\gamma\rceil]$ requires $\omega(N^{1+\delta})$ physical wires when $14\delta+3\gamma<1$. Bottom fan-in, fan-out and sharing are unrestricted. With an uncharged signed integer vote of polynomial $\ell_1$-mass above the three layers, the bound holds when $14\delta+15\gamma<1$. This includes $\mathrm{MAJ}^4$ with all four layers charged. We exclude $O(N^{1.049})$ wires at $\gamma=0.1$ for a single output and $O(N^{1.070})$ at $\gamma=0.001$ for votes. Two restrictions account for sharing without encoding a list of marked positions.

Both regions extend to GapMKtP, GapMKTP and GapMFSP with the same high endpoint and low cutoffs $m^4$, $m^{12}$ and $m^{20}$, respectively. GapMKtP uses a fixed efficient universal printer with self-delimiting parameters, binary data and polynomial simulation overhead. GapMKTP uses a fixed multitape bit machine with binary descriptions and at most quadratic overhead for our direct evaluator. Separately, on the Hatami--Hoza--Tal--Tell promise $\mathrm{GapMCSP}[\lfloor N^{1-10^{-6}}\rfloor,\lceil N/(2m)\rceil]$, we exclude $O(N^{1.11})$ wires at depth three even with the vote.

Lean 4 checks finite arguments and conditional lower bounds. SingleImplementation and VoteImplementation require restriction experiments, circuit simplifications and short descriptions for each eligible circuit. The comparison assumes FullConstruction. Other regimes use PreliminaryConstruction, RefinedConstruction, OnePassConstruction or TwoPassConstruction. The prose proofs supply the generators, shifted-window estimate, circuit reductions and description costs. This work relied extensively on AI assistance under human direction.
\end{abstract}

\section{Introduction}
\label{sec:intro}

How many wires does a shallow circuit need to tell whether a truth table has a small circuit description?
For a table of length $N=2^m$, the description is a fan-in-two Boolean circuit on the $m$ address bits. The solver sees all $N$ table entries.
Our main result concerns $\GapMCSP[m^5,\lceil N^\gamma\rceil]$~\citep{KC00}. A solver must accept tables with descriptions of at most $m^5$ gates and reject tables that require at least $\lceil N^\gamma\rceil$ gates. Its answer between the cutoffs is unrestricted.

We allow arbitrary sharing in a nonuniform depth-three real threshold circuit, including unbounded bottom fan-in and fan-out and edges that skip layers.
Theorem~\ref{thm:doorb} gives a physical wire lower bound of $\omega(N^{1+\delta})$ for a single output when $14\delta+3\gamma<1$.
With a polynomial-mass integer vote above the circuit, the sufficient condition is $14\delta+15\gamma<1$. This also covers four layers of majority gates with all pins charged.
The same argument applies to short fast printers ($\MKtP$, \citealp{Levin84}), random-access bit evaluators ($\MKTP$, \citealp{ABKMR06}) and De Morgan formulas ($\MFSP$), with different low cutoffs.

The proof compares tables generated from short seeds with uniform completions of a partially fixed table~\citep{CKLM19,HHTT21}.
A large enough set of free positions makes almost every uniform completion a NO instance by counting.
The difficulty is to simplify the solver while keeping the description of each generated table short.
In particular, listing the positions that feed heavily shared gates can already exceed the $m^5$ cutoff.
We use two restrictions and mark such positions for the analysis without recording them in the description.

\paragraph{A separate comparison at a larger low cutoff.}
For fixed depth $d$, \citet[Theorems~6.25 and~6.26]{HHTT21} give a wire bound with exponent $1+b_d$ at low cutoff $\lfloor N^{1-b_d}\rfloor$, where $b_d=1/(8\cdot 50^d)$.
At depth three, on $\GapMCSP[\lfloor N^{1-10^{-6}}\rfloor,\lceil N/(2m)\rceil]$, their exponent is $1.000001$.
Corollary~\ref{cor:matched-111} excludes $O(N^{1.11})$ wires on this promise using a full-table generator. The two cutoffs differ from those of Theorem~\ref{thm:doorb}.
We also treat intermediate cutoffs and other fixed depths. Section~\ref{sec:magnification} compares the bounds with the depth and size requirements of hardness magnification~\citep{OS18,MMW19,CJW19,CHOPRS20,OPS21}.

\subsection{Models, Meta-Complexity Promises, and Main Results}
\label{sec:results}

Throughout this paper, $m \ge 1$ denotes the address length and $N = 2^m$ denotes the truth-table length.
All lower bounds hold \emph{almost everywhere} in $m$ (for all sufficiently large $m$, with threshold $m_0$ allowed to depend on fixed rational exponents, fixed wire multipliers, and fixed vote-mass exponents) and quantify over \emph{all} eligible nonuniform circuits at length $N = 2^m$.

\paragraph{Circuit and vote models.}
A \emph{real threshold gate} $g$ on a finite node pool $I$ specifies a multiplicity $\uses_g : I \to \N$, a real weight $\mathrm{weight}_g : I \to \R$, and a real cutoff $t_g \in \R$.
Its effective coefficient is $c_g(i) = 0$ if $\uses_g(i) = 0$ and $c_g(i) = \mathrm{weight}_g(i)$ otherwise, with no integrality, precision, or magnitude bound.
On $x \in \{0,1\}^I$ it computes $\ind[\sum_{i \in I} c_g(i) x_i \ge t_g]$ at physical wire cost $\wires(g) = \sum_{i \in I} \uses_g(i)$.
A \emph{layer} of arbitrary finite width appends fresh gates while keeping all earlier nodes available for free (permitting unbounded fan-out and arbitrary skip edges while charging every physical incoming pin).
A \emph{shared depth-$d$ real threshold circuit} ($\THR^d$) stacks $d$ such layers on the $N$ raw truth-table inputs, with total physical wire count $w = \sum_{r=1}^d \wires(L_r)$.
An \emph{integer vote} $v = (a, \theta)$ on all available nodes $J$ has integer weights $a_j \in \Z$, integer cutoff $\theta \in \Z$, $\ell_1$-mass $\mass(v) = \sum_{j \in J} |a_j|$, and computes $\ind[\sum_{j \in J} a_j z_j \ge \theta]$.
An \emph{unweighted majority} $\MAJ(\uses)$ is the special case $a_j = \uses(j)$ and $\theta = \lfloor (r+1)/2 \rfloor = \lceil r/2 \rceil$ where $r = \sum_j \uses(j)$ is its physical fan-in.
Placing an integer vote of mass at most $N^\kappa$ over a shared $\THR^d$ network gives $\Vote_\kappa \circ \THR^d$. For a polynomial wire budget, choosing $\kappa$ large enough to cover the top fan-in includes $\MAJ \circ \THR^d$ and $\MAJ^{d+1}$.
General real-to-majority simulations~\citep{GHR92} introduce an extra layer and polynomial wire overhead that need not preserve the wire exponents.
In particular, for $\MAJ \circ \THR^d$ and $\MAJ^{d+1}$ the top majority's pins can also be charged inside the same physical wire budget $w$.

\paragraph{Meta-complexity promises and rounding conventions.}
For a complexity measure $K : \{0,1\}^N \to \N$ and integers $s_1 < s_2$, the promise problem $\mathrm{Gap}K[s_1, s_2]$ asks to accept every $x$ with $K(x) \le s_1$ (YES) and reject every $x$ with $K(x) \ge s_2$ (NO).
Any exact decider for $\{x : K(x) \le s\}$ with $s_1 \le s < s_2$ solves $\mathrm{Gap}K[s_1, s_2]$.
Whenever our counting proof bounds exceptions through $s_2$ \emph{inclusively}, we also state the \emph{strict-rejection} form rejecting only $K(x) > s_2$ (which covers exact decision at $s = s_2$ as well).
We study four standard measures on $N = 2^m$ truth-table bits (formalized precisely in Section~\ref{sec:models}):
\begin{itemize}
  \item $\MCSP$: minimum gate count of a fan-in-two Boolean circuit on $m$ inputs over the full $16$-gate binary basis $B_2$.
  \item $\MKtP$: Levin printing complexity $Kt(x) = \min\{|p| + \lceil \log_2 T \rceil\}$ on a fixed efficient universal deterministic printer that outputs the entire $N$-bit table $x$ in $T \ge 1$ steps.
  The printer accepts self-delimiting parameters and binary data and simulates the sequential evaluator with at most polynomial time overhead.
  \item $\MKTP$: random-access complexity $KT(x) = \min\{|p| + T\}$ on a fixed multitape bit machine where program $p$ answers every address query $i \in \{0,1\}^m$ and the end-of-string query in at most $T$ steps.
  Our concrete polylogarithmic exponent $m^{12}$ applies to a machine with a binary description tape and at most quadratic simulation overhead for the direct field-polynomial evaluator of Section~\ref{sec:compilers} (an unspecified universal simulator with arbitrary fixed polynomial overhead yields $m^C$ for a sufficiently large fixed $C$).
  \item $\MFSP$: minimum leaf count of a fan-in-two De Morgan formula (signed variable or constant leaves) on $m$ inputs.
\end{itemize}

\paragraph{Result 1. Unrestricted bottom sharing at polylogarithmic YES cutoffs.}
We first state the two bounds for $\GapMCSP$ and their extensions to three other measures.
Both proofs use the same first restriction. The vote proof (Candidate~V) avoids the marked coordinates in a second restriction. The single-output proof (Candidate~T) allows some of them to survive and uses a shifted-window estimate and two opposite strings.

\begin{theorem}[Unrestricted bottom sharing at polylogarithmic YES cutoffs]
\label{thm:doorb}
Fix constants $c, \kappa \in \N$ and rationals $\delta \ge 0$, $\gamma > 0$.
Let $(K, s_1(m))$ be any of the four meta-complexity measures
\[
  (\MCSP,\, m^5), \qquad (\MKtP,\, m^4), \qquad (\MKTP,\, m^{12}), \qquad (\MFSP,\, m^{20}),
\]
with the printer and bit machine specified above. In particular, $m^4$ assumes efficient sequential printing and $m^{12}$ assumes at most quadratic overhead for the direct bit evaluator of Section~\ref{sec:compilers}. Under an unspecified fixed polynomial simulation overhead for that evaluator, use $m^C$ for sufficiently large fixed $C$.
Set $s_2(m) = \lceil N^\gamma \rceil$.
\begin{enumerate}
  \item[(a)] \emph{(Candidate~V: $\Vote_\kappa \circ \THR^3$, $\MAJ \circ \THR^3$, and $\MAJ^4$.)} Whenever
  \begin{equation}
  \label{eq:region-V}
    14\delta + 15\gamma \;<\; 1,
  \end{equation}
  for all sufficiently large $m$, no shared $\THR^3$ circuit with $w \le c N^{1+\delta}$ physical wires---with no cap on bottom fan-in, bottom fan-out, or sharing---followed by an uncharged signed integer vote of $\ell_1$-mass at most $N^\kappa$ solves $\mathrm{Gap}K[s_1(m), s_2(m)]$, or even the strict-rejection promise accepting $K(x) \le s_1(m)$ and rejecting $K(x) > s_2(m)$.
  \item[(b)] \emph{(Candidate~T: single real $\THR^3$ output.)} Whenever
  \begin{equation}
  \label{eq:region-T}
    14\delta + 3\gamma \;<\; 1,
  \end{equation}
  for all sufficiently large $m$, no single output node of a shared $\THR^3$ circuit with $w \le c N^{1+\delta}$ physical wires (and unrestricted sharing) solves $\mathrm{Gap}K[s_1(m), s_2(m)]$, or even the strict-rejection promise rejecting $K(x) > s_2(m)$.
\end{enumerate}
In particular, both parts also exclude exact decision for $\{x : K(x) \le s\}$ at every integer threshold $s_1(m) \le s \le \lceil N^\gamma \rceil$, and remain valid when $s_1(m)$ is replaced by any larger $N^{o(1)}$ or $N^\beta$ with $\beta < \gamma$.
\end{theorem}

The open regions~\eqref{eq:region-V} and~\eqref{eq:region-T} are exact characterizations of their respective sufficient parameter systems (Lemmas~\ref{lem:V-region} and~\ref{lem:T-region}).
As $\gamma \downarrow 0$, both wire ceilings approach $15/14 \approx 1.071429$; as $\delta \downarrow 0$, the high-cutoff ceiling approaches $1/15 \approx 0.066667$ for Candidate~V and $1/3 \approx 0.333333$ for Candidate~T.
In particular, Candidate~V cannot attain $\gamma = 0.1$ even at $\delta = 0$, whereas Candidate~T attains $\gamma = 0.1$ up to strict wire ceiling $21/20 = 1.05$.
The following examples lie strictly inside these regions. For a majority output we count its pins in the total wire budget. The cited Lean results assume the construction evidence of Section~\ref{sec:scope}.

\begin{corollary}[Concrete unrestricted polylogarithmic lower bounds]
\label{cor:doorb-witnesses}
For every fixed $c, \kappa \in \N$ and all sufficiently large $m$:
\begin{enumerate}
  \item[(a)] No shared $\THR^3$ circuit with $w \le c N^{1.049}$ physical wires solves $\GapMCSP[m^5, \lceil N^{0.1}\rceil]$ (strict ceiling $21/20 = 1.05$; Lean export \id{unrestricted\_thr3\_1049}).
  \item[(b)] No $\Vote_\kappa \circ \THR^3$ circuit with $w \le c N^{1.070}$ physical wires in the three real layers solves $\GapMCSP[m^5, \lceil N^{0.001}\rceil]$ (strict ceiling $1 + 197/2800 \approx 1.070357$; Lean export \id{unrestricted\_vote\_1070}), nor with $w \le c N^{1.034}$ wires on $\GapMCSP[m^5, \lceil N^{0.034}\rceil]$ (Lean export \id{unrestricted\_vote\_1034}).
  \item[(c)] Any $\MAJ \circ \THR^3$ circuit (in particular, any shared depth-four majority circuit $\MAJ^4$) solving $\GapMCSP[m^5, \lceil N^{0.001}\rceil]$ requires strictly more than $c N^{1.070}$ total physical wires across \emph{all four layers combined} (Lean export \id{unrestricted\_maj4\_1070}, via $\kappa = 2$).
\end{enumerate}
The analogous statements hold for $\GapMKtP$ ($m^4$), $\GapMKTP$ ($m^{12}$, under the direct-evaluator condition), and $\GapMFSP$ ($m^{20}$), as well as for strict rejection $K(x) > \lceil N^\gamma \rceil$.
\end{corollary}

\paragraph{Result 2. Full-table bounds and the matched HHTT comparison.}
Define the rational sequence $\{H_d\}_{d \ge 2}$ by starting from $(a_0, q_0, b_0) = (0, 1, 0)$, iterating the affine map
\begin{equation}
\label{eq:H-step-intro}
  u = 2q + b, \qquad (a', q', b') = \big(a + u,\; 1 + a + u/2,\; b + q\big)
\end{equation}
exactly $d - 2$ times, and setting $H_d = a_{d-2} + 3q_{d-2} + b_{d-2}$.
Its first values are
\[
  H_2 = 3, \qquad H_3 = 9, \qquad H_4 = \frac{53}{2}, \qquad H_5 = \frac{149}{2}, \qquad H_6 = \frac{827}{4},
\]
with asymptotic growth base $\lambda_* \approx 2.75$, the positive real root of $(\lambda - 1)^3 - \frac{5}{2}(\lambda - 1) - 1 = 0$.

\begin{theorem}[Full-table depth-$d$ wire lower bounds]
\label{thm:full-table}
Fix an integer $d \ge 2$, constants $c, \kappa \in \N$, and rationals $0 \le \delta < 1/H_d$ and $\beta < 1$ satisfying
\begin{equation}
\label{eq:full-beta}
  1 - \frac{1 - H_d \delta}{2(H_d + 1)} \;<\; \beta \;<\; 1.
\end{equation}
Then for all sufficiently large $m$ (with $N = 2^m$), no shared $\THR^d$ circuit with $w \le c N^{1+\delta}$ physical wires, even augmented by an uncharged signed integer vote of $\ell_1$-mass at most $N^\kappa$ (hence no $\MAJ \circ \THR^d$ or $\MAJ^{d+1}$ circuit within that budget), solves $\GapMCSP[\lfloor N^\beta \rfloor, \lfloor N/(2m) \rfloor]$, $\GapMCSP[\lfloor N^\beta \rfloor, \lceil N/(2m) \rceil]$, or $\GapMKtP[\lfloor N^\beta \rfloor, N/2]$.
\end{theorem}

At $d=3$ and the low cutoff exponent $\beta_3=1-b_3=1-10^{-6}$ of \citet[Theorem~6.26]{HHTT21}, the supremum of $\delta$ in Theorem~\ref{thm:full-table} is
\[
  \Delta_3 \;=\; \frac{1 - 2(H_3 + 1) b_3}{H_3} \;=\; \frac{49{,}999}{450{,}000} \;\approx\; 0.111108889.
\]
If the low cutoff exponent $\beta$ instead tends to $1$, the corresponding supremum tends to $1/9$ (wire power $10/9$).
Taking $\delta=0.11<\Delta_3$ gives the following comparison.

\begin{corollary}[Matched depth-three HHTT promise at $N^{1.11}$ wires]
\label{cor:matched-111}
For every fixed $c, \kappa \in \N$ and all sufficiently large $m$, no shared $\THR^3$ circuit with at most $c N^{1.11}$ physical wires---even followed by a free signed integer vote of $\ell_1$-mass at most $N^\kappa$ (including $\MAJ \circ \THR^3$ and $\MAJ^4$)---solves $\GapMCSP[\lfloor N^{1-10^{-6}} \rfloor, \lfloor N/(2m) \rfloor]$, the ceiling-safe promise $\GapMCSP[\lfloor N^{1-10^{-6}} \rfloor, \lfloor N/(2m) \rfloor + 1]$ (which covers $K \ge \lceil N/(2m) \rceil$ by promise inclusion), or $\GapMKtP[\lfloor N^{1-10^{-6}} \rfloor, N/2]$.
\end{corollary}

In Lean~4, the matched floor and ceiling-safe depth-three exclusions are exported conditionally from \id{FullConstruction} as \id{matched\_depth\_three} and \id{matched\_depth\_three\_ceil}; Section~\ref{sec:full-table} proves the construction hypotheses in prose.
Table~\ref{tab:hhtt-comparison} gives the fixed-depth exponents and distinguishes the published HHTT bound from a retuning of their restriction lemma. HHTT also obtain exponentially small generator error and varying-depth uniformity. We use inverse-polynomial error at fixed depth.

\paragraph{Result 3. Preliminary restriction and refined singleton erasure.}
Spending one preliminary pseudorandom restriction with a simple exterior and an explicit exception list of active multi-input gates replaces the initial state by $(2, 2, 0)$ at the boundary $u \downarrow 2\delta, g \downarrow 0$.
Iterating~\eqref{eq:H-step-intro} exactly $d - 3$ times from $(2, 2, 0)$ defines $\{J_d\}_{d \ge 3}$:
\[
  J_3 = 8, \qquad J_4 = 23, \qquad J_5 = 64, \qquad J_6 = \frac{355}{2}.
\]
The strict limiting wire power $1 + 1/J_d$ reaches $9/8 = 1.125$ at depth three, strictly as an excluded upper boundary on a narrower subcube promise $[N^\beta, N^\gamma]$ (never at equality and never at the full-table high cutoff $N/(2m)$).
At depth three, additionally erasing the unique live variable of every active singleton whose original support exceeds $N^\alpha$ ($\delta + u/2 < \alpha < u$) sharpens both the variable-cutoff infimum and the fixed-gap ceiling.

\begin{theorem}[Preliminary restriction and refined depth-three singleton erasure]
\label{thm:preliminary}
Fix $c, \kappa \in \N$.
\begin{enumerate}
  \item[(a)] \emph{(General depth-$d$ preliminary column.)} For every integer $d \ge 3$ and every rational $0 \le \delta < 1/J_d$, there exist rationals $0 < \beta < \gamma < 1$ such that for all sufficiently large $m$, no shared $\THR^d$ circuit with $w \le c N^{1+\delta}$ wires, even with a free integer vote of mass at most $N^\kappa$, solves $\GapMCSP[\lfloor N^\beta \rfloor, \lfloor N^\gamma \rfloor]$ or $\GapMKtP[\lfloor N^\beta \rfloor, \lfloor N^\gamma \rfloor]$.
  \item[(b)] \emph{(Concrete and refined depth-three bounds on $[N^{0.749}, N^{0.7495}]$.)} At depth $d = 3$ on the fixed promise $[\lfloor N^{0.749} \rfloor, \lfloor N^{0.7495} \rfloor]$ (for either $\MCSP$ or $\MKtP$), the unmodified preliminary schedule excludes $c N^{1+\delta}$ wires for every $\delta < 493/4000 = 0.12325$ (including the concrete witness $c N^{1.12}$), and the refined singleton-erasure schedule excludes $c N^{1+\delta}$ wires for every $\delta < 99/800 = 0.12375$ (including the concrete witness $c N^{1.1235}$).
  Over variable cutoffs, singleton erasure lowers the feasible infimum of $\beta$ from $(3 + 6\delta)/5$ to $(3 + 18\delta)/7$ while preserving the strict wire ceiling $9/8 = 1.125$.
\end{enumerate}
\end{theorem}

\paragraph{Result 4. Bounded sharing and two-layer circuits.}
At real depth two or under explicit first-layer fan-out or fan-in bounds, the restricted circuit simplifies exactly (Section~\ref{sec:restricted-regimes}).

\begin{theorem}[Two-layer vote and bounded-sharing polylogarithmic regimes]
\label{thm:restricted}
Fix $c, \kappa \in \N$ and let $T \in \{\MCSP, \MKtP\}$.
\begin{enumerate}
  \item[(a)] \emph{($\Vote_\kappa \circ \THR^2$ and $\MAJ^3$.)} For every rational $0 < \beta < 1$ and $0 \le \delta < (1 - \beta)/2$, there exists $\gamma \in (\beta, 1)$ such that $\Vote_\kappa \circ \THR^2$ with $c N^{1+\delta}$ wires cannot solve $\mathrm{Gap}T[\lfloor N^\beta \rfloor, \lfloor N^\gamma \rfloor]$ eventually.
  For every $0 \le \delta < 1/2$, there exist $\gamma > 0$ and $k_0 \in \N$ such that the same exclusion holds for $\mathrm{Gap}T[m^k, \lfloor N^\gamma \rfloor]$ for all $k \ge k_0$.
  \item[(b)] \emph{(Bounded bottom fan-out.)} For every $B \in \N$ and rationals $\delta, \alpha \ge 0$ with $8\delta + 3\alpha < 1$, there exist $\gamma > 0$ and $k_0 \in \N$ such that no $\Vote_\kappa \circ \THR^3$ circuit with $c N^{1+\delta}$ wires and first-layer fan-out at most $B N^\alpha$ (counting all later physical uses including skips) solves $\mathrm{Gap}T[m^k, \lfloor N^\gamma \rfloor]$ for $k \ge k_0$.
  \item[(c)] \emph{(Bounded bottom fan-in.)} For every $B \in \N$ and rationals $\delta, \alpha \ge 0$ with $10\delta + 5\alpha < 2$, there exist $\gamma > 0$ and $k_0 \in \N$ such that no $\Vote_\kappa \circ \THR^3$ circuit with $c N^{1+\delta}$ wires and first-layer physical fan-in at most $B N^\alpha$ solves $\mathrm{Gap}T[m^k, \lfloor N^\gamma \rfloor]$ for $k \ge k_0$.
\end{enumerate}
\end{theorem}

\subsection{Scope and Construction Hypotheses}
\label{sec:scope}

\paragraph{Resources and depth.}
All bounds count physical wires. A network of $G$ gates can have $\Theta(G^2)$ interlayer wires, so the same exponents need not hold for gate count.
The polylogarithmic-cutoff results cover at most three unrestricted real threshold layers, possibly followed by the stated vote. They leave an arbitrary fourth real threshold layer open.
The limiting powers $10/9$, $9/8$, $899/800$, $21/20$ and $15/14$ are strict schedule boundaries. Section~\ref{sec:magnification} explains why the results imply no superpolynomial circuit separation.

\paragraph{Machine assumptions.}
Counting descriptions works for every deterministic printer or indexed bit machine in Section~\ref{sec:models}.
The YES constructions require efficient simulation. In Theorem~\ref{thm:doorb} we use the following bounds for fixed accuracy exponent $B$.
For $\MKtP$, the fixed printer encodes the sequential evaluator, self-delimiting parameters and its binary data in $O_B(m^3\log m)$ bits and prints the table in $N^{O_B(1)}$ time, including simulation. This gives a total Levin cost below $m^4$ eventually.
For $\MKTP$, the fixed multitape machine has a binary description tape and at most quadratic overhead for the direct evaluator, including address and end queries. Its description length plus worst-case query time is $O_B(m^{10})$, below $m^{12}$ eventually (Proposition~\ref{prop:compilers}).

\paragraph{What Lean checks.}
Theorem~\ref{thm:doorb} has two conditional counterparts in Lean~4.
For each measure, the hypotheses supply two restriction experiments for every eligible circuit, uniformly in the length and circuit at fixed parameters.
For \id{VoteImplementation}, every successful restriction must reduce all vote inputs to single threshold functions on the same final subcube.
For \id{SingleImplementation}, the experiments can depend on the chosen output. They must supply shifted-window bounds, a reduction with error flags and short descriptions for both opposite fillings of that subcube.
Both require wire accounting, mask and generator guarantees, and description costs for complete tables including both exteriors. Lean proves that successful restrictions exist and derives the exclusions from this evidence.
The matched comparison assumes \id{FullConstruction}. The other bounds assume \id{PreliminaryConstruction}, \id{RefinedConstruction}, \id{OnePassConstruction} or \id{TwoPassConstruction}, each supplying a reduction with the required dimension, description cost and error.
Sections~\ref{sec:tools}--\ref{sec:extensions} give the constructions in prose, using the cited generators~\citep{FK18,HHTT21}. Section~\ref{sec:lean} lists the precise hypotheses and the arguments outside Lean, including the Fourier estimate and the circuit and description compilers.
The authors directed extensive AI assistance in the research, formalization, audits and writing.

\subsection{Comparison with Prior Work}
\label{sec:related}

Valid meta-complexity lower-bound comparisons must match the complexity measure, promise endpoints (YES and NO cutoffs), outer circuit model and depth (including the output gate), counted resource (physical wires vs.\ gates), and quantifier order (almost everywhere vs.\ infinitely often).
Table~\ref{tab:hhtt-comparison} gives the matched comparison against \citet{HHTT21} across depths $d = 3, 4, 5, 6$, and Table~\ref{tab:regime-summary} summarizes all lower-bound regimes proved in this paper.

\begin{table}[t]
\centering
\caption{Wire exponents $1+\delta$ on $\GapMCSP[\lfloor N^{1-b_d}\rfloor,\lceil N/(2m)\rceil]$, where $b_d=1/(8\cdot 50^d)$. The published column gives $b_d$ from \citet[Theorems~6.25--6.26]{HHTT21}. The two limits are rounded suprema for $\delta$, from the retuning in Section~\ref{sec:hhtt-retune} and from $\Delta_d=(1-2(H_d+1)b_d)/H_d$ in Theorem~\ref{thm:full-table}. The last column gives powers strictly inside our range.}
\label{tab:hhtt-comparison}
\small
\begin{tabular}{@{}r r r r r@{}}
\toprule
Depth & Published $b_d$ & Retuned limit $\Delta_{\mathrm{old},d}$ & Our limit $\Delta_d$ & Excluded budget \\
\midrule
$3$ & $10^{-6}$ & $1.2300 \times 10^{-4}$ & $0.111108889$ & $O(N^{1.11})$ \\
$4$ & $2 \times 10^{-8}$ & $3.0850 \times 10^{-6}$ & $0.037735808$ & $O(N^{1.037})$ \\
$5$ & $4 \times 10^{-10}$ & $7.7325 \times 10^{-8}$ & $0.013422818$ & $O(N^{1.013})$ \\
$6$ & $8 \times 10^{-12}$ & $1.9371 \times 10^{-9}$ & $0.004836759$ & $O(N^{1.004})$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[t]
\centering
\caption{Physical wire bounds at $N=2^m$. Each displayed power excludes every fixed constant multiple. The limiting exponents are strict. Vote bounds include $\MAJ\circ\THR^d$ and $\MAJ^{d+1}$ with the majority pins charged. The machine assumptions in Section~\ref{sec:scope} apply throughout.}
\label{tab:regime-summary}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\textwidth}{@{} >{\raggedright\arraybackslash}p{0.19\textwidth} >{\raggedright\arraybackslash}p{0.18\textwidth} >{\raggedright\arraybackslash}p{0.25\textwidth} >{\raggedright\arraybackslash}X @{}}
\toprule
Regime & Circuit model & Promise $[s_1, s_2]$ & Excluded powers and strict limits \\
\midrule
Unrestricted T (Thm.~\ref{thm:doorb}(b), Cor.~\ref{cor:doorb-witnesses}) & Single-output $\THR^3$ & $\MCSP$ ($m^5$), $\MKtP$ ($m^4$), $\MKTP$ ($m^{12}$), $\MFSP$ ($m^{20}$) to $\lceil N^\gamma \rceil$ & $14\delta+3\gamma<1$. This gives $N^{1.049}$ at $\gamma=0.1$ (limit $1.05$). \\
Unrestricted V (Thm.~\ref{thm:doorb}(a), Cor.~\ref{cor:doorb-witnesses}) & $\Vote_\kappa \circ \THR^3$, charged $\MAJ^4$ & Same four low cutoffs to $\lceil N^\gamma \rceil$ & $14\delta+15\gamma<1$. This gives $N^{1.070}$ at $\gamma=0.001$ and $N^{1.034}$ at $\gamma=0.034$. \\
Full-table matched (Cor.~\ref{cor:matched-111}) & $\Vote_\kappa \circ \THR^3$ & $\GapMCSP[\lfloor N^{1-10^{-6}}\rfloor,\allowbreak \lceil N/(2m)\rceil]$ & $N^{1.11}$, with limiting exponent $1+49{,}999/450{,}000$. \\
Full-table depth $d$ (Thm.~\ref{thm:full-table}) & $\Vote_\kappa \circ \THR^d$ ($d=2,\dots,6$ shown) & $\lfloor N^\beta\rfloor$ to $\lceil N/(2m)\rceil$ ($\MCSP$) or $N/2$ ($\MKtP$) & As $\beta\uparrow1$, the limits $1+1/H_d$ are $4/3$, $10/9$, $55/53$, $151/149$, $831/827$. \\
Preliminary and refined (Thm.~\ref{thm:preliminary}) & $\Vote_\kappa \circ \THR^3$ & $[\lfloor N^{0.749}\rfloor,\allowbreak \lfloor N^{0.7495}\rfloor]$ ($\MCSP$, $\MKtP$) & $N^{1.12}$ (limit $1.12325$) and $N^{1.1235}$ (limit $1.12375$), respectively. \\
Two layers and bounded sharing (Thm.~\ref{thm:restricted}) & $\Vote_\kappa \circ \THR^2$, bounded $\Vote_\kappa \circ \THR^3$ & $[m^k,\lfloor N^\gamma\rfloor]$ for sufficiently large fixed $k$ & $\delta<1/2$ at depth two, $8\delta+3\alpha<1$ for fan-out $\le BN^\alpha$, $10\delta+5\alpha<2$ for fan-in $\le BN^\alpha$. \\
\bottomrule
\end{tabularx}
\end{table}

We situate our theorems relative to the closest literature screened through December~17, 2026:
\begin{itemize}
  \item \textbf{Local PRGs for meta-complexity.}
  \citet{CKLM19} introduced the local-PRG framework for $\MCSP$ against formulas, branching programs, and $\AC$ (extended to one-tape machines by \citealp{CHMY20}), and \citet{GIIKT19} proved $\AC[p]$ lower bounds for $\MCSP$ via the coin problem.
  \citet{HHTT21} built locally computable PRGs for constant-depth real threshold circuits, obtaining Theorem~6.26 at wire excess $b_d = 1/(8 \cdot 50^d)$ and low cutoff $N^{1-b_d}$ (and in \citealp{HHTT23} gave average-case $\THR^d$ bounds against depth-$(d+1)$ AND--OR trees).
  Sections~\ref{sec:doorb-vote}--\ref{sec:doorb-single} use single-LTF rounding~\citep{GKMSVV11} and the ordered ROBP generator of \citet{FK18} and \citet[Lemma~6.19]{HHTT21} for the polylogarithmic cutoffs.
  For the separate $N^{1.11}$ comparison, Section~\ref{sec:full-table} uses HHTT's sparse-support generator (Corollary~6.20 and Theorem~6.21) and overwrite hybrid (Theorem~6.24), with a restriction analysis that counts incoming and outgoing wires separately.

  \item \textbf{Threshold circuit lower bounds for other explicit functions.}
  Classical and recent threshold wire lower bounds target parity or algebraically coded functions in $\classP$: \citet{IPS97} ($\Omega(N^{7/6})$ for $\THR^3$ parity), \citet{KW16} ($\widetilde{\Omega}(N^{5/2})$ for $\MAJ \circ \THR^2$ on coded Andreev), \citet{CSS18} (generalized Andreev), \citet{ZL26} ($\Omega(N^{61/48}/\log^{15/2} N)$ for $\THR^3$ parity), and our companion paper \citet{HK26Paper1} ($\Omega(N^{5/3}/\log^{4/3} N)$ for $\Vote \circ \THR^3$ on an AGHP-coded $\classP$ family).
  As shown in Section~\ref{sec:obstructions}, the coupled-lattice and nested-cut dictionary technique of \citet{HK26Paper1} does \emph{not} transfer directly to sparse meta-complexity targets: on any $R$-face containing even one low-complexity table, random banks force an active-price penalty of $\Omega(R N^{7\delta/4})$ versus the unconstrained lattice price $O(R N^{3\delta/2})$, and logarithmic-dimension coded faces can miss the NO set completely.

  \item \textbf{Unrestricted-depth linear gate bounds and other recent preprints.}
  Recent preprints by \citet{Artsemyeu26} (reporting $(2 + 1/105)N - O(s\log(m+s+1))$ De Morgan size for exact $\MCSP$) and \citet{Thistlethwaite26} (reporting $72N/35$ binary gates for gap $\MCSP$) address unrestricted-depth Boolean circuits in linear gate counts rather than superlinear constant-depth real threshold wires.
  \citet{QYZ26} construct a PRG for $k$-out-of-$m'$ halfspaces with polynomial dependence on $\min(k, m' - k + 1)$ and $1/\varepsilon$, which does not yield a polylogarithmic seed for a general central majority at inverse-polynomial error.
  \citet{Hirahara22}, \citet{GJK26}, and \citet{LMP26} address partial $\MCSP$, implicit $\MCSP$, and fixed-time $K^t$ complexity under cryptographic or reduction hypotheses rather than unconditional constant-depth real threshold wire lower bounds.
  In the sources screened through December~17, 2026, we located no prior theorem establishing either the matched depth-three $N^{1.11}$ bound or the unrestricted-sharing polylogarithmic-cutoff regions $14\delta + 15\gamma < 1$ and $14\delta + 3\gamma < 1$.
\end{itemize}

\subsection{Proof Overview}
\label{sec:overview}

All lower bounds in this paper compare a solver-dependent or universal \emph{short-description distribution} (whose every output is a YES instance) against the \emph{uniform distribution on a large subcube} of dimension $M$ (where at most a $2^{-\Omega(M)}$ fraction fails to be a NO instance).

\paragraph{Unrestricted sharing at polylogarithmic cutoffs (Sections~\ref{sec:doorb-vote}--\ref{sec:doorb-single}).}
To eliminate the explicit exception list altogether, assign each bottom gate its incoming-plus-outgoing price $\pi_g = \wires(B_g) + D_g$ (summing to $W = O(N^{1+\delta})$) and pick a threshold $F = N^{2a}$.
A first affine mask of density $p \asymp N^{\ell-1}$ with $3\ell + 2\delta < 1$ and an ROBP-fooled exterior leaves \emph{zero} active multi-input bottom gates, so every surviving bottom gate is a single literal.
Instead of erasing expensive gates ($\pi_g > F$) from the description, we merely \emph{mark} their single surviving coordinate in a set $B_0$ of size $|B_0| \lesssim N^{\ell+\delta-a}$, while paying every outgoing middle occurrence of cheap singletons ($\pi_g \le F$), bounding unmarked middle incidences by $I = \sum_j |\supp(M_j) \cap U| \lesssim N^{\ell+\delta+a}$ ($U = [M] \setminus B_0$).
\begin{itemize}
  \item \textbf{Vote route (Candidate~V, Section~\ref{sec:doorb-vote}).}
  A second affine mask $Q$ of density $q \asymp N^{\lambda-\ell}$ misses $B_0$ with high probability once $a > \delta + \lambda$.
  Conditioning carefully in three stages---fixing marked signs under fair bits to shift cutoffs, returning to the \emph{full} fixed score (including the marked columns) to compare unconditionally against the independent pseudorandom exterior, and only then dropping the avoidance indicator $1_E$ from the nonnegative rank majorant---eliminates all active multi-input middle gates on $Q$.
  Every third-layer gate collapses to a single LTF on $qM = \Theta(N^\lambda)$ bits, so a third ROBP-fooled source fools every child simultaneously; linearity on the vote's signed integer margin forces a contradiction whenever $14\delta + 15\gamma < 1$.
  No list of $B_0$ ever enters the YES description: the assembled word uses only two affine maps and three polylogarithmic-seed ROBP sources.
  \item \textbf{Single-output route (Candidate~T, Section~\ref{sec:doorb-single}).}
  For a single real output of the third layer, we drop the avoidance event $E$ (requiring only $a > \delta$) and allow old marks to survive into $Q$.
  For each middle gate touching $Q \cap U$, we test \emph{every} good live incidence $i$ at both fixings $x_i = \pm 1$ against a shifted cutoff window of radius $t_0 v$ ($t_0 = C\sqrt{\ln N}$).
  If some pivot $i$ passes both branches, we replace the gate by a unary function of $x_i$ plus at most two single-LTF error flags; if \emph{every} pivot fails, we keep the gate exact and move all its good live bits into the bad set $Z$.
  Because every charged incidence failed its own shifted test, $|Z| = o(qM)$ whenever $14\delta + 3\gamma < 1$, yielding a surrogate $\widetilde{C}(y) = \ind[L(y_G) + b(y_Z) \ge 0]$ with homogeneous linear $L$ independent of $y_Z$.
  Controlling the sum of flags on $Y$, $-Y$, and the two independent-good resamplings $(R, Y_Z)$ and $(R, -Y_Z)$ yields a single simple word $y$ accepted at both $y$ and $-y$ with small hybrid error; selecting $z \in \{y, -y\}$ with $L(z_G) \le 0$ forces $b(z_Z) \ge 0$, whence antipodal symmetry $R \leftrightarrow -R$ forces acceptance of $> 1/4$ of the $G$-face, contradicting the exponentially small non-NO density.
\end{itemize}

\paragraph{Full-table and preliminary restrictions (Sections~\ref{sec:tools}--\ref{sec:preliminary}).}
For a shared $\THR^d$ network of total padded wire budget $W = O(N^{1+\delta})$, we separate the current bottom input incidences $V$, the original upper-layer budget $W$, and each bottom gate's outgoing multiplicity $D_g$.
Under a $jh$-wise independent live mask of density $p$ and independent fair exterior signs, we pair a disjoint-monomial Markov inequality (controlling mask averages without multiplying per-gate live supports by $h$) with a coordinatewise H\"older read-bounded MGF inequality.
Dyadic bucketing of active singletons by $D_g$---crucially rounding the kept singleton count \emph{down} per bucket---shrinks the next layer's incoming incidence to $\wtO(W\sqrt{p})$ while charging excess gates and active large-support multi-input gates to a decision tree with LTF error indicators.
Iterating across $d - 2$ intermediate layers and one terminal layer yields a sparse-support leaf bank on $N' = O(PN + m)$ coordinates; applying the sparse-support PRG of \citet{HHTT21} inside reverse-chronological Ajtai--Wigderson overwrites yields the recurrence $H_d$ and Theorem~\ref{thm:full-table}.
Replacing the first round by a single affine-prefix mask with an ROBP-fooled exterior and explicitly listing the surviving inputs of active multi-input gates (and, in the refined variant, large-support singletons) yields $J_d$ and Theorem~\ref{thm:preliminary}.

\section{Circuit Models, Meta-Complexity Measures, and Description Counting}
\label{sec:models}

We write $\Bit = \{0,1\}$, $\val(0) = 0$, $\val(1) = 1$, and $\sgn(0) = -1$, $\sgn(1) = +1$, writing $\ind[P] \in \{0,1\}$ for the indicator of a proposition $P$.
For $m \in \N$, $\mathrm{Word}(m) = \Bit^{[m]}$ and $\mathrm{Table}(m) = \Bit^{\mathrm{Word}(m)} \cong \Bit^N$ with $N = 2^m$.

\subsection{Shared Threshold DAGs, Normalization, and Integer Votes}
\label{sec:model-defs}

Following \id{Models.lean}, a \emph{real threshold gate} $g = (\uses_g, \mathrm{weight}_g, t_g)$ on finite node pool $I$ has $\uses_g : I \to \N$, $\mathrm{weight}_g : I \to \R$, and $t_g \in \R$; its effective coefficient is $c_g(i) = 0$ if $\uses_g(i) = 0$ and $\mathrm{weight}_g(i)$ otherwise, its wire count is $\wires(g) = \sum_{i \in I} \uses_g(i)$, and its evaluation is $g(x) = \ind[\sum_{i \in I} c_g(i) \val(x_i) \ge t_g]$.
A \emph{layer} $L$ on $I$ of width $W_L \in \N$ extends the node pool to $I \sqcup [W_L]$ with wire cost $\wires(L) = \sum_{j \in [W_L]} \wires(L_j)$.
Inductively, a \emph{depth-$d$ shared DAG} $C \in \mathrm{DAG}(m, d)$ stacks $d$ layers on $\mathrm{Word}(m)$ with total physical wire count $\wires(C) = \sum_{r=1}^d \wires(L_r)$ and node evaluation vector $C.\mathrm{run}(x) \in \Bit^{\mathrm{Nodes}(C)}$.

An \emph{integer vote} $v = (a, \theta)$ on $J$ has weights $a : J \to \Z$, cutoff $\theta \in \Z$, $\ell_1$-mass $\mass(v) = \sum_{j \in J} |a_j|$, and evaluates $v(z) = \ind[\sum_{j \in J} a_j \val(z_j) \ge \theta]$.
For a real cutoff $\theta_0 \in \R$ on an integer score, rounding upward to $\theta = \lceil \theta_0 \rceil$ preserves the Boolean function identically (\id{Vote.ceiling\_eval}): $\sum_j a_j \val(z_j) \ge \theta_0 \iff \sum_j a_j \val(z_j) \ge \lceil \theta_0 \rceil$.
The unweighted physical majority $\MAJ(\uses)$ for $\uses : J \to \N$ sets $a_j = \uses(j)$ and $\theta = \lfloor (r+1)/2 \rfloor$ where $r = \sum_j \uses(j)$, so $\mass(\MAJ(\uses)) = r$ (\id{Vote.majority\_mass}); even ties accept, including $r = 0$.
Every single output node $j \in J$ is a mass-$1$ projection vote (\id{Vote.projection\_mass}).

\begin{remark}[DAG normalization, sign coordinates, and skip padding]
\label{rem:dag-norm}
Every acyclic depth-at-most-$d$ real threshold circuit with arbitrary parallel wires, negated inputs, constants, strict inequalities, and skips maps into our layered model without wire overhead: layer each gate by longest path from raw inputs, merge parallel weights on a source--destination pair while summing multiplicities into $\uses_g(i)$, convert negated inputs $a(1 - x_i)$ to $-a x_i$ with shifted cutoff, convert strict inequalities $> t$ on the finite cube to $\ge t'$ using the minimum attained score strictly above $t$, and pass between $\{0,1\}$ and $\{-1,+1\}$ via $w_i(2x_i - 1) = 2w_i x_i - w_i$.
Conversely, whenever our prose analysis (Sections~\ref{sec:full-table}--\ref{sec:doorb-single}) requires \emph{adjacent-layer} incidence accounting with no skip edges, we delete constant gates (absorbing them into cutoffs) and insert at most one shared copy-identity node per surviving source at each missing intermediate layer.
Since a circuit with $w$ physical wires has at most $N + w$ nonconstant nodes at each layer, padding skips at fixed depth $d$ produces an adjacent-layer network of total physical wire budget $W \le d(N + w) = O_d(N + w)$ without increasing the asymptotic exponent $\delta$ in $w \le c N^{1+\delta}$.
Similarly, a signed or complemented top majority with $p_j$ positive and $q_j$ negated pins has integer vote weights $a_j = p_j - q_j$ and $\ell_1$-mass $\sum_j |p_j - q_j| \le \sum_j (p_j + q_j)$, so it is covered directly by $\Vote_\kappa \circ \THR^d$ whenever its fan-in fits $N^\kappa$.
\end{remark}

\subsection{Meta-Complexity Measures and Exact Counting Bounds}
\label{sec:counting}

Let $N = 2^m$ and let $K : \mathrm{Table}(m) \to \N$ be one of our four complexity measures.
For $s_1 < s_2$, the gap promise $\mathrm{Gap}K[s_1, s_2]$ has YES set $\{x : K(x) \le s_1\}$ and NO set $\{x : K(x) \ge s_2\}$; a Boolean function $f : \mathrm{Table}(m) \to \Bit$ \emph{solves} the gap iff $f(x) = 1$ on every YES input and $f(x) = 0$ on every NO input.
Clearly, if $f$ decides $\{x : K(x) \le s\}$ exactly for any $s_1 \le s < s_2$, then $f$ solves $\mathrm{Gap}K[s_1, s_2]$ (\id{exact\_solves\_gap}); if instead the NO set is tightened to $\{x : K(x) > s_2\} = \{x : K(x) \ge s_2 + 1\}$ (strict rejection), then exact decision at $s = s_2$ is covered as well.

\begin{definition}[Formal models for the four measures]
\label{def:measures}
Fix $m \ge 1$ and $N = 2^m$.
\begin{enumerate}
  \item \textbf{Circuit size $\MCSP(m, s)$ (\id{Counting.lean}):} A rooted acyclic fan-in-two Boolean circuit of size $s$ on $m$ inputs specifies for each gate $u \in [s]$ a truth table $\phi_u \in \Bit^4$ (all $16$ binary operations) and an ordered pair of predecessor wires $(a_u, b_u)$ drawn from $[m] \sqcup \Bit \sqcup [s]$ (raw inputs, free constants $0,1$, or earlier gates), plus a distinguished output wire $r \in [m] \sqcup \Bit \sqcup [s]$, such that every gate lies in the predecessor closure of $r$ (rooted) and admits a strict topological rank (acyclic).
  Let $\MCSP(m, s)$ be the set of truth tables computable by such a circuit of at most $s$ gates.
  (Any general fan-in-two circuit prunes to its reachable subgraph without increasing gate count, and any complete fixed binary basis simulates $B_2$ within a constant factor, absorbed by our $O_B(m^4) < m^5$ slack.)
  \item \textbf{Levin printing complexity $\MKtP(U, s)$ (\id{Counting.lean}):} A deterministic printer $U$ at output length $N$ maps a binary program $p \in \{0,1\}^n$ to either $\mathrm{none}$ or $\mathrm{some}(x, T)$ with $x \in \mathrm{Table}(m)$ and elapsed step count $T \ge 1$.
  Set $x \in \MKtP(U, s)$ iff there exist $n\in\N$, $p \in \{0,1\}^n$ and $T \ge 1$ with $U(p) = \mathrm{some}(x, T)$ and $n + \lceil \log_2 T \rceil \le s$.
  \item \textbf{Random-access indexed complexity $\MKTP(U_{\mathrm{idx}}, s)$ (\id{DoorBMain.lean}):} An indexed bit machine $U_{\mathrm{idx}}$ takes a binary program $p \in \{0,1\}^n$ and either an address query $i \in \Bit^m$ or an end-of-string query $\bot$, returning a bit (or end bit) together with a positive step count.
  A table $x \in \mathrm{Table}(m)$ has $x \in \MKTP(U_{\mathrm{idx}}, s)$ iff there exist $n\in\N$, $p \in \{0,1\}^n$ and $T \ge 1$ with $n + T \le s$ such that $U_{\mathrm{idx}}(p, i)$ returns $x(i)$ in at most $T$ steps for every $i \in \Bit^m$ and returns the end indicator on $\bot$ in at most $T$ steps.
  \item \textbf{De Morgan formula size $\MFSP(m, s)$ (\id{DoorBMain.lean}):} A De Morgan formula on $m$ inputs is a rooted binary tree whose internal nodes are binary $\land / \lor$ gates and whose leaves are signed variables ($x_i$ or $\neg x_i$, $i \in [m]$) or constants ($0, 1$), with size equal to the number of leaves (at least $1$).
  Let $\MFSP(m, s)$ be the set of truth tables computable by a De Morgan formula of at most $s$ leaves.
\end{enumerate}
\end{definition}

A \emph{subcube} (or \emph{face}) $\mathcal{F} = (\mathrm{pos}, \xi)$ of dimension $M$ in $\mathrm{Table}(m)$ consists of an injective map $\mathrm{pos} : [M] \hookrightarrow \Bit^m$ and an exterior assignment $\xi \in \mathrm{Table}(m)$; for $z \in \Bit^M$, $\mathrm{fill}_{\mathcal{F}}(z)$ places $z_j$ at $\mathrm{pos}(j)$ and $\xi(u)$ outside $\mathrm{Im}(\mathrm{pos})$.
Because $\mathrm{fill}_{\mathcal{F}}$ is injective (\id{Subcube.injective}), any exception set $A \subseteq \mathrm{Table}(m)$ with $|A| \le 2^b$ occupies at most $|A|/2^M \le 2^{b-M}$ fraction of the uniform completions on $\mathcal{F}$ (\id{subcube\_density}, \id{density\_gap}), regardless of how adversarially $\mathcal{F}$ or $\xi$ depends on the circuit.

\begin{lemma}[Description counting bounds; \id{Counting.lean}, \id{Density.lean}, \id{DoorBMain.lean}]
\label{lem:counting}
For all $m \ge 1$ and $s \in \N$:
\begin{enumerate}
  \item[(a)] \emph{(Exact rooted circuits; \id{rooted\_circuit\_count}, \id{mcsp\_count}.)} The number of truth tables of circuit size exactly $s$ is at most $(s + m + 2)\,[16(s + m + 2)^2]^s / s!$.
  Hence whenever $m + 2 + s \le 2^m$,
  \[
    |\MCSP(m, s)| \;\le\; 2^{3m + 2 + (m + 6) s}
  \]
  (\id{circuitBound\_power}).
  Moreover, at $s = \lfloor N/(2m) \rfloor$ we have $\log_2 |\MCSP(m, s)| \le (1/2 + o(1)) N$, and explicitly for all $m \ge 32$, $|\MCSP(m, \lfloor N/(2m) \rfloor)| \le 2^{\lfloor 3N/4 \rfloor}$ (\id{full\_circuit\_count}, \id{through\_floor}).
  \item[(b)] \emph{(Printers and indexed machines; \id{mktp\_count}, \id{indexed\_count}.)} For any deterministic printer $U$ or indexed bit machine $U_{\mathrm{idx}}$, $|\MKtP(U, s)| \le 2^{s+1} - 1$ and $|\MKTP(U_{\mathrm{idx}}, s)| \le 2^{s+1} - 1$.
  At $s = N/2 - 1$ and $m \ge 32$, $|\MKtP(U, N/2 - 1)| \le 2^{\lfloor 3N/4 \rfloor}$ (\id{full\_program\_count}).
  \item[(c)] \emph{(De Morgan formulas; \id{formula\_count}.)} $|\MFSP(m, s)| \le (2m + 7)^{2s}$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(a), fix a rooted acyclic circuit $C$ of $s$ gates.
Because every gate is reachable from the distinguished output $r$ along an ordered sequence of left/right predecessor pointers, any permutation $\pi \in S_s$ of gate indices that preserves $r$, gate functions, and ordered predecessor pairs fixes every gate inductively along its path from $r$ (\id{Code.labels\_injective}).
Hence the $s!$ relabelings of one chosen canonical circuit per truth table are pairwise distinct inside the set of all $(s + m + 2)[16(s + m + 2)^2]^s$ syntactic descriptions, justifying division by $s!$.
Summing over sizes $0 \le r \le s$ and using $(r + m + 2) \le 2^m$ gives $|\MCSP(m, s)| \le (s + 1)(s + m + 2)[16(s+m+2)^2]^s \le 2^{3m + 2 + (m+6)s}$.
For $s = \lfloor N/(2m) \rfloor$, Stirling's approximation on $s!$ yields $\log_2 \frac{[16(s+m+2)^2]^s}{s!} \le s \log_2(16 e (s + m + 2)^2 / s) = (1/2 + o(1)) N$ for $s \ge N/m^2$ (and $O(N/m)$ below $N/m^2$), while the explicit non-asymptotic bound $3m + 2 + (m+6)\lfloor N/(2m)\rfloor \le \lfloor 3N/4 \rfloor$ holds directly for all $m \ge 32$.
Part~(b) holds because every output of cost $\le s$ is determined by a binary program $p$ of length $n \le s$ (at most $\sum_{n=0}^s 2^n = 2^{s+1} - 1$ strings), since $T \ge 1$ makes $\lceil \log_2 T \rceil \ge 0$ and $T \ge 1$ nonnegative.
For~(c), encode each formula of $r \le s$ leaves in postfix notation (with $2r - 1$ tokens from an alphabet of $2m + 4$ leaves plus $\land, \lor$, padded to length $2s$ by a sentinel token); injectivity of postfix decoding (\id{Formula.encode}) bounds $|\MFSP(m, s)| \le (2m + 7)^{2s}$.
\end{proof}

\subsection{Signed-Margin Vote Contradiction}
\label{sec:vote-contradiction}

Our vote lower bounds use a single finite contradiction principle---a signed-margin counterpart to the discriminator lemma of \citet{HMPST93}---that never assumes independence among the children of the vote.

\begin{lemma}[Common-source vote contradiction; \id{Vote.contradiction}, \id{Vote.predictor\_correlation}]
\label{lem:vote-contradiction}
Let $v = (a, \theta)$ be an integer vote of mass $S = \mass(v)$ on a finite child index set $J$, and let $f_j : \mathrm{Table}(m) \to \Bit$ ($j \in J$) be the child functions.
Let $P$ be a distribution over $\mathrm{Table}(m)$ supported entirely on YES instances of a gap promise $\Pi$, and let $Q$ be a distribution over $\mathrm{Table}(m)$ with $\Prb_{x \sim Q}[x \notin \Pi_{\mathrm{NO}}] \le \rho$.
Assume that for every child $j \in J$,
\[
  \big|\E_{x \sim P}[\val(f_j(x))] - \E_{x \sim Q}[\val(f_j(x))]\big| \;\le\; \varepsilon.
\]
If $(S + 1)\rho + S \varepsilon < 1$, then $x \mapsto v((f_j(x))_{j \in J})$ does not solve $\Pi$.
\end{lemma}

\begin{proof}
Define the odd integer margin $M(z) = 1 - 2\theta + 2\sum_{j \in J} a_j \val(z_j) \in \Z$.
Then $M(z) \ge 1$ whenever $v(z) = 1$, and $M(z) \le -1$ whenever $v(z) = 0$.
Suppose for contradiction that $v \circ f$ solves $\Pi$.
Since $P$ is supported on $\Pi_{\mathrm{YES}}$, $M(f(x)) \ge 1$ everywhere on $P$, so $\E_P[M(f)] \ge 1$.
On the other hand, if $v \circ f$ were identically $1$ on $Q$, then $\rho < 1/(S+1) \le 1$ guarantees at least one $x_0 \in \mathrm{supp}(Q) \cap \Pi_{\mathrm{NO}}$ where $v(f(x_0)) = 0$, impossible.
Thus there exists $x_0$ with $M(f(x_0)) \le -1$.
Since $|M(z) - M(z')| \le 2S$ for all $z, z'$ (\id{Vote.margin\_range}), we have $M(f(x)) \le -1$ for every $x \in \Pi_{\mathrm{NO}}$ and $M(f(x)) \le 2S - 1$ for every $x \notin \Pi_{\mathrm{NO}}$, whence
\[
  \E_Q[M(f)] \;\le\; -1 + 2S\rho \;\le\; -1 + 2(S + 1)\rho.
\]
Hence $\E_P[M(f)] - \E_Q[M(f)] \ge 2 - 2(S + 1)\rho$.
By linearity of expectation and the child fooling hypothesis,
\[
  \E_P[M(f)] - \E_Q[M(f)]
  \;=\; 2 \sum_{j \in J} a_j \Big(\E_P[\val(f_j)] - \E_Q[\val(f_j)]\Big)
  \;\le\; 2 S \varepsilon.
\]
Combining the two bounds gives $1 \le (S + 1)\rho + S \varepsilon$, contradicting $(S + 1)\rho + S \varepsilon < 1$.
\end{proof}

\begin{remark}[Constant decisions and the constant predictor]
\label{rem:const-pred}
Notice that Lemma~\ref{lem:vote-contradiction} handles constant votes automatically without excluding trivial cutoffs.
Independently, when applying discriminator-style correlation bounds over a vote of mass $S$ (Section~\ref{sec:obstructions}), one must include the constant predictor $1$ (indexed by \id{none} in \id{Vote.predictor\_correlation}) alongside the physical children $j \in J$ to obtain correlation at least $1/(2S+1)$; physical children alone can all have zero correlation with a constant vote (e.g., $\mathrm{OR}(x, \neg x) \equiv 1$ on a balanced bit).
\end{remark}

\section{Fair Restrictions, Concentration, and Local PRG Building Blocks}
\label{sec:tools}

We assemble the four technical engines shared across our lower bounds: concentration for read-bounded signs and limited-independence masks, fair exact and shifted-window activation bounds for arbitrary real thresholds, affine masks and monotone ROBP rounding for single-LTF PRGs, and explicit bit-cost compilers for all four meta-complexity measures.

\subsection{Concentration for Limited-Independence Masks and Read-Bounded Signs}
\label{sec:conc}

\begin{lemma}[Read-bounded exponential moment; \id{product\_holder}, \id{read\_mgf}, \id{read\_tail}]
\label{lem:read-mgf}
Let $Y = (Y_1, \dots, Y_M)$ be independent uniform bits and let $\{B_g\}_{g \in \mathcal{G}}$ be Boolean events where $B_g$ depends only on coordinates in a support set $S_g \subseteq [M]$ such that every coordinate $i \in [M]$ belongs to at most $R \ge 1$ supports $S_g$ (counting repetitions of identical gates separately).
Put $X = \sum_{g \in \mathcal{G}} \ind[B_g]$ and $\mu = \E[X]$.
Then for every $t \ge 0$,
\[
  \E\big[e^{X / R}\big] \;\le\; \prod_{g \in \mathcal{G}} \big(\E[e^{\ind[B_g]}]\big)^{1/R} \;\le\; e^{(e-1)\mu / R},
  \qquad
  \Prb\big[X > (e-1)\mu + R t\big] \;\le\; e^{-t}.
\]
\end{lemma}

\begin{proof}
Pad each coordinate's list of incident events with dummy constant-$1$ factors so every coordinate appears in exactly $R$ factors.
Integrating out one coordinate $Y_i$ at a time and applying H\"older's inequality with $R$ equal exponents $R$ pulls the product outside the expectation coordinate by coordinate, yielding $\E[\prod_g e^{\ind[B_g]/R}] \le \prod_g (\E[e^{\ind[B_g]}])^{1/R}$.
Since $e^{\ind[B_g]} = 1 + (e-1)\ind[B_g]$ and $1 + u \le e^u$, this is at most $\prod_g e^{(e-1)\Prb[B_g]/R} = e^{(e-1)\mu/R}$.
Markov's inequality on $e^{X/R}$ gives the tail bound.
\end{proof}

\begin{lemma}[Disjoint-monomial Markov inequality; \id{Majorant.disjoint\_markov}]
\label{lem:disjoint-markov}
Let $Z \in \{0,1\}^M$ be a $jh$-wise independent mask of marginal density $p \in [0, 1]$ (meaning $\E[\prod_{i \in A} Z_i] = p^{|A|}$ for every subset $A \subseteq [M]$ with $|A| \le jh$), and let $\{S_g\}_{g \in \mathcal{G}}$ have read at most $R$.
For each $g \in \mathcal{G}$, suppose $0 \le b_g(Z) \le 1$ is dominated pointwise by a nonnegative-coefficient multilinear polynomial $P_g(Z) = \sum_{A \subseteq S_g,\, |A| \le j} c_{g,A} \prod_{i \in A} Z_i$ of degree at most $j$.
Put $U = \sum_{g \in \mathcal{G}} \sum_A c_{g,A} p^{|A|}$ (the independent mean of $\sum_g P_g$).
Then
\begin{equation}
\label{eq:disjoint-markov}
  \Prb\!\left[\sum_{g \in \mathcal{G}} b_g(Z) \;>\; j h R + 2 U\right] \;\le\; 2^{-h}.
\end{equation}
\end{lemma}

\begin{proof}
If $U = 0$ then every $c_{g,A} = 0$ (or $p = 0$ on nonempty supports), forcing $\sum_g b_g(Z) = 0$ almost surely and making~\eqref{eq:disjoint-markov} trivial.
Assume $U > 0$ and define distributed weights $a_{g,A}(Z) = c_{g,A} Z_A \cdot b_g(Z) / P_g(Z)$ when $P_g(Z) > 0$ (and $0$ otherwise), where $Z_A = \prod_{i \in A} Z_i$.
Then $a_{g,A}(Z) \ge 0$, $\sum_A a_{g,A}(Z) = b_g(Z) \le 1$, and $a_{g,A}(Z) \le c_{g,A} Z_A$ pointwise.
Consider the sum $W_h(Z)$ of products $\prod_{r=1}^h a_{g_r, A_r}(Z)$ over all ordered $h$-tuples $((g_1, A_1), \dots, (g_h, A_h))$ whose supports $A_1, \dots, A_h$ are \emph{pairwise disjoint} (gates $g_r$ may repeat, and empty sets $A_r = \varnothing$ may repeat).
Given any prefix of fewer than $h$ disjoint sets with union $S$, we have $|S| \le j(h-1) < jh$, and each coordinate $i \in S$ touches at most $R$ gates $g$, each contributing total weight $\sum_A a_{g,A}(Z) = b_g(Z) \le 1$; hence the blocked mass is at most $|S| R \le j h R$.
On the event $\sum_g b_g(Z) > jhR + 2U$, every prefix leaves strictly more than $2U$ available mass for the next disjoint factor, so by induction $W_h(Z) > (2U)^h$.
Conversely, replacing every $a_{g_r, A_r}(Z)$ by $c_{g_r, A_r} Z_{A_r}$ first (before taking expectations!) and using pairwise disjointness with $|\bigcup_{r=1}^h A_r| \le jh$ yields
\[
  \E[W_h(Z)]
  \;\le\; \sum_{\text{disjoint } (A_1,\dots,A_h)} \prod_{r=1}^h c_{g_r, A_r}\, \E\!\left[\prod_{r=1}^h Z_{A_r}\right]
  \;=\; \sum_{\text{disjoint}} \prod_{r=1}^h c_{g_r, A_r} p^{|A_r|}
  \;\le\; U^h.
\]
Markov's inequality yields $\Prb[W_h(Z) > (2U)^h] \le U^h / (2U)^h = 2^{-h}$.
\end{proof}

Combining Lemmas~\ref{lem:read-mgf} and~\ref{lem:disjoint-markov} (\id{two\_stage\_tail}) immediately handles two-stage random restrictions: if $\Prb_Y[B_g \mid Z] \le b_g(Z)$ and $\sum_g b_g(Z)$ satisfies~\eqref{eq:disjoint-markov}, then $\Prb_{Z,Y}[\sum_g \ind[B_g] > (e-1)(jhR + 2U) + R t] \le 2^{-h} + e^{-t}$.
In particular, for live support sizes $T_g = \sum_{i \in S_g} Z_i$ of degree-$f_g$ gates in a network of budget $W = N^{O(1)}$, setting $K_g = \lceil C_1 m (1 + p f_g) \rceil$ and applying Lemma~\ref{lem:disjoint-markov} to the degree-$j$ elementary symmetric polynomial $P_g(Z) = \binom{T_g}{j} / \binom{K_g}{j}$ with $j = \lceil C_2 m \rceil$ ($C_1 \gg C_2$) makes $U \le \sum_g (2 f_g p / K_g)^j \le N^{-C_3}$, proving that at most $O(m h R)$ gates exceed $T_g > K_g$ except with probability $2^{-h}$---without multiplying the ordinary per-gate live support bound by $h$.

\subsection{Exact Activation and Shifted-Window Concentration for Real Thresholds}
\label{sec:activation}

Consider a real linear threshold gate $g$ on $f$ active coordinates, oriented in sign variables $x \in \{-1,+1\}^f$ with sorted positive weights $w_1 \ge w_2 \ge \cdots \ge w_f > 0$ and real cutoff $\theta$.
Given a live mask $Z \in \{0,1\}^f$ (with $T = \sum_{i=1}^f Z_i$) and independent fair fixed signs $Y_i \in \{-1,+1\}$ on $\{i : Z_i = 0\}$, let $X = \sum_{i : Z_i = 0} w_i Y_i$ be the fixed score and $H = \sum_{i : Z_i = 1} w_i$ be the live half-range.

\begin{lemma}[Ranked exact activation; \id{Activation.ranked\_activation}, \id{Ranks.multi\_mean}]
\label{lem:ranked-act}
For every fixed mask $Z \in \{0,1\}^f$, the gate $g$ is nonconstant under the fixed signs $Y$ iff $\theta - H \le X < \theta + H$, and its conditional exact-activity probability satisfies
\begin{equation}
\label{eq:ranked-act}
  \Prb_Y\big[\text{$g$ active} \mid Z\big] \;\le\; 2 \sum_{i=1}^f \frac{Z_i}{\sqrt{i}}.
\end{equation}
Consequently, for any mask law with marginals $\Prb[Z_i = 1] \le p$ and distinct-pair bounds $\Prb[Z_i = Z_k = 1] \le p^2$ ($i \ne k$),
\begin{equation}
\label{eq:act-moments}
  \Prb_{Z,Y}[\text{$g$ active}] \;\le\; 4 p \sqrt{f},
  \qquad
  \Prb_{Z,Y}[\text{$g$ active and } T \ge 2] \;\le\; 4 \min\!\big(p^2 f^{3/2},\, p \sqrt{f}\big) \;\le\; 4 f p^{3/2}.
\end{equation}
\end{lemma}

\begin{proof}
If $T = 0$ then $H = 0$ and the half-open interval $[\theta - H, \theta + H)$ is empty.
Otherwise cover $[\theta - H, \theta + H)$ by two half-open intervals of length $w_i$ for each live rank $i$ with $Z_i = 1$.
For a given live rank $i$, if at least $\lceil (i-1)/2 \rceil$ of the earlier ranks $\{1, \dots, i-1\}$ are fixed, condition on all fixed signs outside that fixed prefix $P_i$: since every weight in $P_i$ is at least $w_i$, switching any nonempty comparable subset of $P_i$ changes $X$ by at least $2 w_i$, so the assignments landing in a length-$w_i$ half-open interval form an antichain in $\{0,1\}^{|P_i|}$, whose probability is at most $\binom{|P_i|}{\lfloor |P_i|/2 \rfloor} 2^{-|P_i|} \le 1/\sqrt{i}$ by Sperner's theorem (\id{Activation.sperner\_slice}).
Summing the two pieces per rank gives $2/\sqrt{i}$.
If instead fewer than $(i-1)/2$ earlier ranks are fixed (or if $i = 1$), then $\sum_{k \le i} Z_k / \sqrt{k} \ge \frac{1}{2}$, so the right-hand side of~\eqref{eq:ranked-act} is already at least $1$.
Taking expectation over $Z$ using $\sum_{i=1}^f i^{-1/2} \le 2\sqrt{f}$ gives $\Prb[\text{active}] \le 4 p \sqrt{f}$.
On the event $T \ge 2$, we have $Z_i \le Z_i \sum_{k \ne i} Z_k$, whose expectation is at most $(f-1)p^2 \le f p^2$, yielding $4 p^2 f^{3/2}$; taking the geometric mean $\sqrt{(p^2 f^{3/2})(p\sqrt{f})} = f p^{3/2}$ completes~\eqref{eq:act-moments}.
\end{proof}

When charging \emph{all} live coordinates of large-support gates (in intermediate layers of Section~\ref{sec:full-table} and in the pivot test of Section~\ref{sec:doorb-single}), exact nonconstancy is replaced by a shifted-window event around the cutoff.
Let $v = (\sum_{i=1}^f Z_i w_i^2)^{1/2}$ be the live $\ell_2$-norm, and for $t_0 \ge 1$ let $B(t_0)$ be the event that $v > 0$ and $|X - \theta| \le t_0 v$.
Whenever $B(t_0)$ fails, replacing the gate by its constant value at the fixed score $X$ (zero error if $v = 0$) errs under fresh uniform live signs $x_{\mathrm{live}}$ only if the live sign sum deviates by at least $t_0 v$ in the required direction; the standard exponential moment $\E[\exp(\lambda \sum_{i:Z_i=1} w_i x_i)] = \prod_{i:Z_i=1} \cosh(\lambda w_i) \le \exp(\lambda^2 v^2/2)$ at $\lambda = t_0/v$ bounds this error by $\exp(-t_0^2/2)$, and the disagreement event is a single LTF (or its complement) on the live bits.

\begin{lemma}[Shifted-window concentration with conditional and marginal forms]
\label{lem:window-conc}
Let $g$ have sorted weights $w_1 \ge \cdots \ge w_f > 0$, $t_0 \ge 1$, $q \in (0, 1]$, and $r = \lfloor 1/q \rfloor$ (with $r = 1/q$ when $q$ is dyadic).
Put $\sigma^2 = \sum_{i > r} w_i^2$ and $L = \max(\sigma, \sqrt{r}\, w_{r+1})$ (omitting empty sums).
\begin{enumerate}
  \item[(a)] \emph{(Linear mask majorant.)} There exists an absolute constant $C_0 > 0$ such that for every fixed mask $Z \in \{0,1\}^f$ and every real cutoff $\theta$ (independent of the fixed signs $Y$),
  \begin{equation}
  \label{eq:window-poly}
    \Prb_Y\big[v > 0 \text{ and } |X - \theta| \le t_0 v \,\big|\, Z\big]
    \;\le\; C_0 t_0 \!\left(\sqrt{q} + \sum_{i \le r} \frac{Z_i}{\sqrt{i}} + \sum_{i > r} \frac{Z_i w_i^2}{\sqrt{q}\, L^2}\right)
  \end{equation}
  (omitting the last sum if $L = 0$).
  \item[(b)] \emph{(Marginal form.)} Consequently, for \emph{any} mask law on $\{0,1\}^f$ whose individual marginals satisfy $\Prb[Z_i = 1] \le q$ for every $i$ (even with arbitrary correlations among the $Z_i$) and independent fair fixed signs $Y$ given $Z$,
  \begin{equation}
  \label{eq:window-marginal}
    \Prb_{Z,Y}\big[v > 0 \text{ and } |X - \theta| \le t_0 v\big] \;\le\; C_1 t_0 \sqrt{q}
  \end{equation}
  for an absolute constant $C_1 > 0$ independent of $f$, the weights $w_i$, and the cutoff $\theta$.
\end{enumerate}
\end{lemma}

\begin{proof}
First note $v \le \sum_{i \le r} Z_i w_i + v_{\mathrm{tail}}$, where $v_{\mathrm{tail}} = (\sum_{i > r} Z_i w_i^2)^{1/2}$.
Split the closed interval $[\theta - t_0 v, \theta + t_0 v]$ into a head portion of total length at most $2 t_0 \sum_{i \le r} Z_i w_i$ and a remaining tail interval of radius $b = t_0 v_{\mathrm{tail}}$ (whose center may depend on $Z$).
Covering each head segment of length $2 t_0 w_i$ by $\lceil 2 t_0 \rceil$ half-open pieces of length $w_i$ and applying the antichain proof of Lemma~\ref{lem:ranked-act} bounds the head probability by $O(t_0 \sum_{i \le r} Z_i/\sqrt{i})$.
For the tail interval of radius $b$, consider four exhaustive cases:
\begin{enumerate}
  \item $L = 0$: there are no tail coordinates ($f \le r$), so $b = 0$ and the head cover suffices.
  \item $L = \sqrt{r}\, w_{r+1} > 0$: if at least half of $\{1, \dots, r\}$ are live, then $\sum_{i \le r} Z_i / \sqrt{i} \ge \Omega(\sqrt{r}) = \Omega(1/\sqrt{q})$ and~\eqref{eq:window-poly} is trivial.
  Otherwise, at least $r/2$ fixed head weights satisfy $w_i \ge w_{r+1} = L/\sqrt{r}$; covering the length-$2b$ interval by $\lceil 2b / w_{r+1} \rceil + 1 = O(1 + b\sqrt{r}/L)$ pieces of length $w_{r+1}$ and conditioning on all other signs gives mass $O(r^{-1/2} + b/L) = O(\sqrt{q} + t_0 v_{\mathrm{tail}}/L)$.
  \item $L = \sigma > 0$ and $v_{\mathrm{tail}}^2 > \sigma^2/2$: then $\sum_{i > r} Z_i w_i^2 / (\sqrt{q}\, L^2) > 1/(2\sqrt{q}) \ge 1/2$, making~\eqref{eq:window-poly} trivial.
  \item $L = \sigma > 0$ and $v_{\mathrm{tail}}^2 \le \sigma^2/2$: then the \emph{fixed} tail weights $\{w_i : i > r, Z_i = 0\}$ have squared $\ell_2$-norm $s^2 = \sigma^2 - v_{\mathrm{tail}}^2 \ge \sigma^2/2$ and maximum magnitude $w \le w_{r+1} \le L/\sqrt{r} \le \sqrt{2q}\,\sigma$.
  Condition on the fixed head signs (shifting $\theta$ to $\theta'$), put $X_{\mathrm{tail}} = \sum_{i>r, Z_i=0} w_i Y_i$, and let $D = 4(b + w) > 0$.
  Using the kernel $K(u) = \sinc^2(u) = (\sin u / u)^2$ (with $K(0) = 1$), on $|X_{\mathrm{tail}} - \theta'| \le b$ we have $|u| = |X_{\mathrm{tail}} - \theta'|/D \le 1/4$, where $\sin u / u \ge 1 - u^2/6 \ge 95/96$, so $K(u) \ge (95/96)^2$.
  Since $K(u) = \int_{-2}^2 \frac{2 - |z|}{4} e^{i z u}\, dz$ (characteristic function of the sum of two independent uniform random variables on $[-1, 1]$), taking expectation over the independent fixed tail signs gives
  \[
    \E\big[K((X_{\mathrm{tail}} - \theta')/D)\big]
    \;=\; \int_{-2}^2 \frac{2 - |z|}{4} \cos\!\left(\frac{z\theta'}{D}\right) \prod_{\substack{i > r \\ Z_i = 0}} \cos\!\left(\frac{z w_i}{D}\right) dz.
  \]
  Because $|z w_i / D| \le 2w / (4w) = 1/2$ for every factor and $\cos u \le e^{-u^2/2}$ on $[-1/2, 1/2]$ (as $\tan u \ge u$ for $u \ge 0$), taking absolute values and extending the Gaussian integral to $\R$ yields
  \[
    \Prb\big[|X_{\mathrm{tail}} - \theta'| \le b\big]
    \;\le\; \left(\frac{96}{95}\right)^2 \cdot \frac{1}{2} \int_{-\infty}^\infty e^{-s^2 z^2 / (2 D^2)}\, dz
    \;=\; \left(\frac{96}{95}\right)^2 \frac{\sqrt{2\pi}\, D}{2s}
    \;<\; \frac{6(b + w)}{s}.
  \]
  Substituting $s \ge L/\sqrt{2}$ and $w \le \sqrt{2q}\, L$ gives $O(\sqrt{q} + b/L) = O(\sqrt{q} + t_0 v_{\mathrm{tail}}/L)$.
\end{enumerate}
In all cases, the elementary AM--GM inequality $v_{\mathrm{tail}}/L \le \sqrt{q} + v_{\mathrm{tail}}^2 / (\sqrt{q}\, L^2)$ establishes~\eqref{eq:window-poly}.
Finally, taking expectations under any mask law with marginals $\Prb[Z_i = 1] \le q$, using $\sum_{i \le r} i^{-1/2} \le 2\sqrt{r} \le 2/\sqrt{q}$ and $\sum_{i > r} w_i^2 / L^2 = \sigma^2 / L^2 \le 1$, yields~\eqref{eq:window-marginal}.
\end{proof}

\subsection{Affine Prefix Masks and Monotone ROBP Rounding for Single-LTF PRGs}
\label{sec:robp}

To sample exact-size masks with short descriptions, identify a power-of-two universe $[D]$ ($D = 2^d$) with $\Bit^d$.
For an integer $0 \le k \le d$, set $p = 2^{-k}$, pick an invertible matrix $A \in \mathrm{GL}_d(\Bit)$ and vector $b \in \Bit^d$ uniformly at random, and declare $x \in \Bit^d$ \emph{live} iff the first $k$ bits of $Ax + b$ are all zero.
Then the live set has \emph{exact} cardinality $p D = 2^{d-k}$, indexed canonically by the $(d-k)$-bit suffix of $Ax + b$.
Because the affine group acts transitively on ordered pairs of distinct vectors in $\Bit^d$, the live indicators satisfy
\begin{equation}
\label{eq:affine-law}
  \Prb[i \text{ live}] = p, \qquad
  \Prb[j \text{ live} \mid i \text{ live}] = \frac{p D - 1}{D - 1} \;\le\; p \quad (i \ne j),
\end{equation}
so pair probabilities are at most $p^2$ and conditional marginals given any single live pivot $i$ remain at most $p$.
Storing $(A, b)$ takes $d^2 + d \le m^2 + m$ bits.

Next, for any fixed $B > 0$ and $1 \le n \le N = 2^m$, set $\eta = N^{-B}$. We construct a polylogarithmic-seed PRG with error at most $\eta/2$ for each real linear threshold function on $n$ bits.
Following \citet{GKMSVV11} and \citet[Lemma~6.19]{HHTT21}, fix any LTF $g$ on $n$ ordered bits.
At each layer $j \in \{0, \dots, n\}$, the residual functions obtained from prefixes $x_{\le j}$ are nested cuts of a single suffix affine score, hence totally ordered by pointwise inclusion.
Set bucket width $\Delta = \eta / (4n)$ and partition reachable residual functions into at most $\lfloor 1/\Delta \rfloor + 1 \le 4n/\eta + 1$ buckets according to $\lfloor p_{\mathrm{suf}} / \Delta \rfloor$, where $p_{\mathrm{suf}}$ is acceptance probability under a uniform suffix.
Construct an upper (resp.\ lower) read-once branching program (ROBP) of width $W_{\mathrm{BP}} \le 4n/\eta + 1$ by retaining the pointwise maximum (resp.\ minimum) residual function per nonempty bucket and transitioning from a stored representative by taking its exact $0/1$ successor and rounding up (resp.\ down) in its bucket.
Taking a successor preserves pointwise order, so the resulting programs satisfy $g_- \le g \le g_+$ on every input.
Under a uniform input $U$, the average of the two exact successor probabilities equals the current suffix probability. Rounding changes this average by at most $\Delta$ in the chosen direction.
Telescoping from the common initial mean $\mu=\E[g(U)]$ gives a loss of at most $n\Delta=\eta/4$ \emph{per side} (\id{robp\_width}, \id{robp\_telescope}).
Thus
\[
  \mu-\eta/4 \le \E[g_-(U)] \le \mu \le \E[g_+(U)] \le \mu+\eta/4,
\]
and the combined sandwich gap is at most $2n\Delta=\eta/2$.
If a source $Y$ fools each bounding program to error $\eta/4$, each direction uses only its own rounding loss. In particular,
\[
  \mu-\eta/2 \le \E[g_-(Y)] \le \E[g(Y)] \le \E[g_+(Y)] \le \mu+\eta/2
\]
(\id{robp\_sandwich}, \id{fromRoundedTests}).
A score interval is a difference of two halfspaces, so its error is at most $\eta$. The seed contains no gate weights, cutoffs or rounded states.

Pad $n$ to $N=2^m$ with ignored bits and use the iterated half-live generator of \citet[Lemma~6.3]{FK18} and \citet[Lemma~6.19 and proof of Theorem~6.18]{HHTT21}.
Take $k=\lceil 16(B+2)m\rceil$ and $t=2k=O_B(m)$. In each of $m$ independent rounds, draw the half-live mask and the value string independently, each from a $t$-wise independent distribution. Use a fresh $t$-wise independent fill for the remaining live positions.
The mask is in particular $k$-wise independent, as required for the one-round error bound $N W_{\mathrm{BP}}^2 2^{-k/2}$. Its $t$-wise independence gives survival probability $2^{-mt}=N^{-t}$ for any specified $t$ coordinates.
The final fill is uniform on at most $t$ survivors. The probability of more survivors is at most $\binom{N}{t}N^{-t}\le 1/t!\le 2^{1-t}$.
Since $W_{\mathrm{BP}}\le 4N^{B+1}+1\le 5N^{B+1}$, the total error is at most
\[
  m N W_{\mathrm{BP}}^2 2^{-k/2} + 2^{1-t}
  \;\le\; 25m N^{-6B-13} + 2^{1-t} \;<\; \frac{N^{-B}}{4}
\]
for all sufficiently large $m$.
Each $t$-wise independent bit stream is realized by evaluating a random degree-below-$t$ polynomial over $\F_{2^m}$ at distinct $m$-bit addresses and applying a fixed nonzero $\Bit$-linear functional (Vandermonde interpolation guarantees exact $t$-wise independence).

\subsection{Complete-Table Description Compilers Across All Four Measures}
\label{sec:compilers}

In the polylogarithmic lower bounds (Theorems~\ref{thm:doorb} and~\ref{thm:restricted}), each table that we generate as a YES instance $x \in \mathrm{Table}(m)$ is assembled from at most two invertible affine address maps $(A_1, b_1)$ on $\Bit^m$ and $(A_2, b_2)$ on $\Bit^{d_1}$ (selecting prefixes of lengths $m - d_1$ and $d_1 - d_2$) together with three independent single-LTF PRGs of accuracy $\eta = N^{-B}$: the first exterior off mask~1, the second exterior inside mask~1 and off mask~2, and the fresh source (or its bitwise complement) inside mask~2.
No record of marked coordinates, failed gates, or circuit weights ever appears in the table description.

\begin{proposition}[Complete-table complexity envelopes]
\label{prop:compilers}
Fix a positive integer accuracy exponent $B$.
For each measure use the corresponding implementation of the independent streams, with the field-polynomial construction for (a)--(c) and the separating tables for (d).
For the fixed machines of Section~\ref{sec:scope}, there is a constant $C_B$ such that, for all sufficiently large $m$, the following bounds hold for every choice of the two affine maps and the three PRG seeds of accuracy $\eta=N^{-B}$. Each bound applies to the resulting complete $N$-bit table $x$ and its inner-complemented twin.
\begin{enumerate}
  \item[(a)] \emph{($\MCSP$):} $x$ has a fan-in-two Boolean circuit on $m$ inputs of at most $C_B m^4$ gates ($< m^5$ eventually).
  \item[(b)] \emph{($\MKtP$):} $x$ has Levin printing cost at most $C_B m^3 \log m$ ($< m^4$ eventually) on the fixed efficient universal printer.
  \item[(c)] \emph{($\MKTP$):} $x$ has random-access complexity at most $C_B m^{10}$ ($< m^{12}$ eventually) on a fixed multitape bit machine with binary description tape and at most quadratic simulation overhead for the direct field-polynomial evaluator below.
  \item[(d)] \emph{($\MFSP$):} Using the $\F_Q$ separating-table instantiation below, $x$ has a De Morgan formula on $m$ inputs of at most $C_B m^{13} \log m$ leaves ($< m^{20}$ eventually).
\end{enumerate}
\end{proposition}

\begin{proof}
For (a)--(c), fix an irreducible degree-$m$ polynomial over $\Bit$. Across all three ROBP sources there are at most $3(2m + 1)$ independent degree-$< t$ polynomial streams over $\F_{2^m}$ with $t = O_B(m)$, using at most $3(2m+1) t m = O_B(m^3)$ seed bits plus $O(m^2)$ bits for the two affine maps and the fixed irreducible modulus.
\begin{enumerate}
  \item[(a)] Evaluating the two affine maps and prefix tests takes $O(m^2)$ gates.
  Each multiplication in $\F_{2^m}$ by schoolbook binary convolution and fixed-modulus reduction takes $O(m^2)$ Boolean gates, and Horner evaluation across $3(2m+1)$ streams of degree $< t$ performs $O_B(m^2)$ field multiplications and additions, plus $O(m)$ multiplexing to pick the first fixing round and the appropriate source.
  Total gate count: $O_B(m^4)$.
  \item[(b)] Encode the fixed sequential evaluator, its self-delimiting parameters and the $O_B(m^3)$ seed, map and modulus bits on the printer's binary data tape. Even encoding the data by a chain of states takes only $O_B(m^3\log m)$ bits.
  The evaluator loops over all $2^m$ addresses in $N\cdot\mathrm{poly}_B(m)$ steps. A fixed polynomial simulation overhead gives $T=N^{O_B(1)}$, so $\lceil\log_2 T\rceil=O_B(m)$ and $Kt(x)\le C_B m^3\log m$.
  \item[(c)] On a multitape bit machine storing the seed coefficients in Horner order on a dedicated tape, each field multiplication runs in $O(m^3)$ steps ($O(m^2)$ bit operations with $O(m)$ local scans) and streams through the seed tape a constant number of times per queried address $i \in \Bit^m$ (and answers the end query $\bot$ in $O(m)$ steps), yielding native query time $O_B(m^5)$ and description length $O_B(m^3)$.
  Under a direct evaluator with at most quadratic simulation overhead, the simulated query time plus description length is at most $C_B m^{10}$.
  (An unspecified universal simulator with arbitrary fixed polynomial overhead instead yields $m^C$ for a sufficiently large constant $C$.)
  \item[(d)] Unfolding the Horner circuit of~(a) would blow up formula depth.
  Instead, to generate each $t$-wise independent stream by a polynomial-size De Morgan formula, choose the least power of two $Q > \binom{t}{2} m$, so $Q = O_B(m^3)$, and view each $m$-bit address $u = (u_0, \dots, u_{m-1})$ as the polynomial $P_u(X) = \sum_{j=0}^{m-1} u_j X^j$ over $\F_Q$.
  Any two distinct addresses differ by a nonzero polynomial of degree $< m$, which has fewer than $m$ roots in $\F_Q$; hence among any $t$ distinct addresses at most $\binom{t}{2}(m-1) < Q$ evaluation points $a \in \F_Q$ witness a collision, leaving at least one separating point $a^* \in \F_Q$.
  Draw an independent uniform table $R_a : \F_Q \to \Bit$ for every $a \in \F_Q$ and output $\bigoplus_{a \in \F_Q} R_a(P_u(a))$.
  Conditional on all tables $R_a$ ($a \ne a^*$), the table $R_{a^*}$ assigns independent uniform bits to the $t$ distinct points $P_u(a^*)$, yielding exact $t$-wise independence.
  For each fixed $a \in \F_Q$, every bit of $P_u(a)$ (also after composing with an affine address map) is an affine $\Bit$-linear form in the $m$ input bits, computable by a balanced XOR De Morgan formula of $O(m^2)$ leaves (by $T(2k) \le 4 T(k)$).
  One table lookup $R_a(P_u(a))$ is a disjunction over at most $Q$ keys of $\log_2 Q$-way conjunctions of literals, costing $O(Q \log Q \cdot m^2)$ leaves.
  Taking a balanced XOR over $Q$ lookups multiplies the maximum leaf cost by $Q^2$.
  Finally, selecting the first fixing round across $m$ rounds by explicitly repeating prior live-mask tests multiplies by $O(m^2)$, and combining the three sources and prefix conjunctions adds only a constant factor.
  The total leaf count is $O(m^2 \cdot Q^2 \cdot (Q \log Q \cdot m^2)) = O_B(m^{13} \log m)$. \qedhere
\end{enumerate}
\end{proof}

\section{Full-Table Local PRG Schedule and Matched Depth-Three Bounds}
\label{sec:full-table}

We now prove Theorem~\ref{thm:full-table} and Corollary~\ref{cor:matched-111} by replacing the restriction stage of \citet[Sections~6.1--6.3]{HHTT21} with an incoming-plus-outgoing wire analysis that feeds directly into their sparse-support leaf-bank PRG and overwrite hybrid.

\subsection{One Complete Layer with Sharing}
\label{sec:one-layer}

Consider an adjacent-layer real threshold circuit (Remark~\ref{rem:dag-norm}) with current bottom input incidence $V$, original total padded wire budget $W = O(N^{1+\delta})$ across all layers, bottom gate supports $f_g$, and bottom outgoing multiplicities $D_g$ into the next layer.
Let $h \ge C m$ be an integer accuracy parameter, $p \le 1/2$ a dyadic density with $1/p \le N^{O(1)}$, and $R \ge 1$ a read cap.
Draw a $C' h m$-wise independent live mask $Z$ of density $p$ and independent fair fixed signs $Y$ on its complement (using full independence if $C' h m \ge N$).
Here $\wtO(\cdot)$ suppresses fixed powers of $m$ only, never powers of $h$.

\begin{lemma}[One-layer restriction decision tree]
\label{lem:one-layer}
Under the setup above, there exists a decision tree making variable queries and single-LTF queries on the live coordinates such that, on every leaf that does not abort with an error flag, the restricted circuit drops by one real threshold layer, every queried variable is absent from the residual leaf circuit, and:
\begin{enumerate}
  \item[(a)] \emph{(Intermediate round, $d \ge 3$ remaining layers.)} With $t = C\sqrt{h}$, every path makes at most $\wtO(pV/R + V p^{3/2} \sqrt{h} + R h)$ variable queries and $\wtO(R h)$ LTF queries, produces at most $W$ single-LTF replacement error indicators per leaf, leaves residual bottom input incidence $V_{\mathrm{next}} = O(W\sqrt{p})$ (while retaining upper-layer budget $W$), and has total expected error (overflow plus replacement indicators over the restriction and a uniform live completion) at most $2^{-h}$.
  \item[(b)] \emph{(Terminal round, $d = 2$ remaining layers.)} Every path makes at most $\wtO(pV/R + h)$ variable queries and $\wtO(V p^{3/2} + R h)$ LTF queries, leaves a single LTF (or constant) per output at every non-aborted leaf, introduces no approximate replacement indicators, and aborts with probability at most $2^{-h}$.
\end{enumerate}
\end{lemma}

\begin{proof}
First identify the set $H_{\mathrm{heavy}}$ of raw coordinates of bottom read degree $> R$; there are at most $V / R$ such positions.
Fix all fixed positions of $H_{\mathrm{heavy}}$ from $Y$ and query all live positions of $H_{\mathrm{heavy}}$ at the top of the tree.
By Lemma~\ref{lem:disjoint-markov} at read $1$, the number of live heavy queries is $O(p V/R + h)$ except with probability $2^{-2h}$ (otherwise abort with a constant-$1$ error flag).
Crucially, revealing the entire fair assignment to $H_{\mathrm{heavy}}$ leaves the mask $Z$ and all remaining fixed signs $Y$ completely independent; reduce all bottom supports by removing $H_{\mathrm{heavy}}$ before ranking, so every remaining coordinate has read at most $R$.

Now apply Lemma~\ref{lem:disjoint-markov} to the conditional activation majorants and Lemma~\ref{lem:read-mgf} to the realized indicators across dyadic buckets (taking constant slack in $h$ for polynomially many buckets; any overflow aborts with a constant-$1$ error flag).
The list of active gates and their buckets is determined solely by $(Z, Y)$ and the heavy answers \emph{before} any further queries:
\begin{enumerate}
  \item \emph{Overflow live supports:} By Section~\ref{sec:conc}, at most $O(m h R)$ gates have live support $T_g > C_1 m(1 + p f_g)$ except with probability $2^{-2h}$; query each such gate as an individual LTF.
  \item \emph{Active singletons ($T_g = 1$):} Bucket bottom gates by dyadic outgoing multiplicity $D \le D_g < 2D$.
  In a bucket of $b$ gates, truncating~\eqref{eq:ranked-act} at $r = 1/p$ and adding $2\sqrt{p}$ for any rank $> r$ yields a degree-$1$ majorant of independent mean $O(b\sqrt{p})$.
  By Lemmas~\ref{lem:disjoint-markov}--\ref{lem:read-mgf}, at most $C_0 b\sqrt{p} + O(R h)$ active singletons occur except with probability $2^{-2h}$.
  Query the excess above $\lfloor C_0 b\sqrt{p} \rfloor$ as individual LTFs (rounding the kept count \emph{down} is essential: rounding up for a single high-fan-out gate could violate the outgoing budget).
  The kept singletons are literals whose outgoing charge sums over buckets to $\sum 2D \lfloor C_0 b\sqrt{p} \rfloor \le 2 C_0 \sqrt{p} \sum D_g = O(W\sqrt{p})$.
  \item \emph{Active multiples ($T_g \ge 2$) in an intermediate round:} For small supports $f_g < 1/p$, Lemma~\ref{lem:ranked-act} gives degree-$2$ majorant $2\sum_{i \ne k} Z_i Z_k / \sqrt{i}$ of independent mean $O(V p^{3/2})$; query the $O(R h)$ excess gates as LTFs and query all $O(m)$ live inputs of each of the $O(V p^{3/2})$ kept gates.
  For large supports $f_g \ge 1/p$, bucket by dyadic support $F \le f_g < 2F$ ($b$ gates, $b F \le V$).
  By Lemma~\ref{lem:window-conc}(a) with $t = C\sqrt{h}$, the near-cutoff gates have linear majorant of independent mean $O(b t \sqrt{p})$, so at most $O(b t \sqrt{p} + R h)$ occur per bucket.
  Query the $O(R h)$ excess gates as LTFs, query all $O(m p F)$ live inputs of each kept near-cutoff gate (summing over buckets to $\wtO(V p^{3/2} \sqrt{h})$ variable queries), and replace every off-window gate by its nearer fixed-score constant while recording its single-LTF disagreement indicator on the leaf.
  Over the original uniform live signs (prior to later queries), the sum of replacement errors has expectation at most $W e^{-t^2/2} \le 2^{-2h}$ for large $C$.
  \item \emph{Active multiples in the terminal round:} No approximation or $t$ is needed.
  Using~\eqref{eq:ranked-act} directly on all $T_g \ge 2$ gives independent mean $O(V p^{3/2})$; query every active multiple as an individual LTF ($\wtO(V p^{3/2} + R h)$ LTF queries) and fold all singletons into the top threshold without fan-out bucketing.
\end{enumerate}
Substitute queried values on each branch (reusing answers if a variable appears twice); no residual leaf circuit reads any variable queried along its path, and no upper layer gains wires.
Combining the $O(2^{-2h})$ overflow probabilities with the $W e^{-t^2/2}$ replacement mean gives total expected error at most $2^{-h}$.
\end{proof}

\subsection{Iterated Decision Trees, Sparse Leaf Banks, and Overwrite Hybrids}
\label{sec:iter-overwrite}

To iterate Lemma~\ref{lem:one-layer} across $d - 1$ layers, track current path caps $D$ (variable queries) and $M$ (LTF queries) on a decision tree whose leaf $\lambda$ carries a residual circuit and at most $e = O_d(W + 1)$ single-LTF error indicators dominating $|T - C|$ pointwise (cf.\ \citealp[Definitions~6.1--6.4 and Proposition~6.9]{HHTT21}).
At the next stage, set
\[
  h \;=\; \lceil C(M + m) \rceil
\]
and apply a fresh mask of density $p$ and fresh fair exterior.
Because an old path is determined by a full uniform input independently of the fresh mask, Lemma~\ref{lem:disjoint-markov} bounds its surviving variable queries by $O(p D + h)$ except with probability $2^{-2h}$ (otherwise stop with a constant-$1$ error flag).
Attach Lemma~\ref{lem:one-layer} at each continuing leaf $\lambda$.
Let $V_\lambda$ be the event of the old variable answers at $\lambda$ and $A_\lambda$ its old LTF answers.
Because the residual circuit at $\lambda$ reads none of the variables in $V_\lambda$, its new local error $E_\lambda$ is independent of $V_\lambda$ (though not of $A_\lambda$); dropping $A_\lambda$ and noting that each full assignment reaches at most $2^M$ leaves via LTF branches gives (\id{adaptive\_error})
\[
  \E\!\left[\sum_\lambda \ind[V_\lambda \cap A_\lambda]\, E_\lambda\right]
  \;\le\; \sum_\lambda \Prb[V_\lambda]\, \E[E_\lambda]
  \;\le\; 2^M \cdot 2^{-h} \;=\; 2^{-\Omega(M + m)}.
\]
Old indicators retain their expected value under fair completion of the fresh live bits.
Iterating through all $d - 1$ rounds yields a final decision tree whose non-aborted leaves compute a single LTF per output and carry $e = O_d(W + 1)$ single-LTF error flags, with arbitrarily small inverse-polynomial expected error $\tau_0 = N^{-C_0}$.

\paragraph{Instantiating the sparse-support HHTT PRG and overwrite hybrid.}
Sample each stage's $C' h m$-wise independent dyadic mask via \citet[Claim~4.8]{HHTT21} (polynomial evaluation in characteristic two, seed and local bit time $h m \cdot \polylog(N)$) and intersect the stage masks on the ambient coordinate space $[N]$.
The final density is the product $P = \prod_{r=1}^{d-1} p_r$, and by Lemma~\ref{lem:disjoint-markov} the surviving coordinate set $S$ satisfies $|S| \le N' = O(PN + m)$ except with negligible overflow probability $\tau_{\mathrm{ovf}}$ (on overflow masks, substitute the trivial constant $0/1$ sandwich of gap $1$, matching \id{SparseRestrictedSandwich.trivial} and \id{sparse\_terminal\_covered}).
On every good mask ($|S| \le N'$), every leaf path indicator is a conjunction of variable answers (one LTF) times at most $M$ LTF answers, so expanding $T \pm E$ over the $L \le 2^{D+M}$ leaves writes both envelopes as linear combinations of at most $L(e+1)$ terms, each a Boolean combination of at most $K + 1 = M + 2$ halfspaces depending \emph{only} on the common coordinate set $S$ of size at most $N'$ (\id{SparseLeafBank}).

By \citet[Corollary~6.20 and Theorem~6.21]{HHTT21}, there exists a single locally computable PRG $G$ on $[N]$ independent of $S$ and the circuit that fools every sparse halfspace test on at most $N'$ coordinates and $M + 2$ halfspaces to error $\eta_0 = \eta / (L(e+1))$ with seed length and local bit-evaluation time
\begin{equation}
\label{eq:hhtt-sparse-cost}
  \wtO\!\Big(\sqrt{N' \big(D + M + \log(e+1) + \log(1/\eta)\big)}\Big).
\end{equation}
Finally, perform $J = \lceil C_2 P^{-1} m \rceil$ independent Ajtai--Wigderson overwrite trials starting from the all-zero string, writing a fresh draw of $G$ onto a fresh intersected mask at each trial~\citep[Theorem~6.24]{HHTT21}.
Analyzing the replacement of an initial uniform string by these $J$ writes in reverse chronological order---fixing all later writes first so the target on earlier inputs is merely a restriction of the same wire-budgeted circuit (\id{SparseWriter.hybrid}, \id{SparseWriter.fools}, \id{Reduction.fromSparseTrees})---gives total fooling error at most $N(1-P)^J + J(L(e+1)\eta_0 + \tau)$, which can be made smaller than $2^{-(\kappa m + 3)}$ for any fixed $\kappa \in \N$ while paying $J = \wtO(1/P)$ times the per-trial mask and filling cost~\eqref{eq:hhtt-sparse-cost}.

\subsection{Exponent Schedule, Proof of Theorem~\ref{thm:full-table}, and HHTT Retuning}
\label{sec:hhtt-retune}

Track exponents of $N$ (absorbing fixed powers of $m$ via strict power slack).
At the start of a round, let the live dimension be $N^{1-a}$, current bottom input incidence $\wtO(N^{1-a+q-g})$, variable query cap $\wtO(N^{1-a-g})$, and LTF query cap $\wtO(N^b)$, where $g > 0$ is the desired query saving relative to the live dimension.
Initially $(a, q, b) = (0, \delta + g, 0)$.
At each of the $d - 2$ intermediate rounds, set $R \asymp N^q$ and $p \asymp N^{-u}$ with
\[
  u \;=\; 2q + b, \qquad (a', q', b') \;=\; (a + u,\; \delta + g + a + u/2,\; b + q).
\]
One checks directly (\id{Schedule.stage\_balance}): the heavy query term $pV/R$ has exponent $(1 - a + q - g) - u - q = 1 - a' - g$; the active variable term $V p^{3/2} \sqrt{h}$ has exponent $(1 - a + q - g) - \frac{3}{2} u + \frac{1}{2} b = 1 - a' - g$; the old variable cap $pD$ scales to $1 - a' - g$; the LTF query term $Rh$ has exponent $b + q = b'$; and the next bottom incidence $W\sqrt{p}$ has exponent $1 + \delta - u/2 = 1 - a' + q' - g$.
At the terminal round ($d = 2$ layers left), take $u = 2q$ and set $a_f = a + 2q$, $b_f = b + q$; both $V p^{3/2}$ and $Rh$ fit the final query budget $\wtO(N^{1 - a_f - g})$ provided
\begin{equation}
\label{eq:terminal-test}
  a + 3q + b + g \;<\; 1.
\end{equation}
Because $a$ and $b$ are nondecreasing, \eqref{eq:terminal-test} automatically absorbs all earlier additive $Rh$ and mask-independence charges.
By homogeneity in $\delta + g$, \eqref{eq:terminal-test} is identically $H_d(\delta + g) + g < 1$ (\id{Schedule.full\_cost}), where $H_d$ is defined by~\eqref{eq:H-step-intro}.
Since the linear update matrix has entries $(1, 2, 1;\, 1, 1, 1/2;\, 0, 1, 1)$, its characteristic polynomial is $(\lambda - 1)^3 - \frac{5}{2}(\lambda - 1) - 1 = 0$ with Perron root $\approx 2.75$, producing $H_2 = 3$, $H_3 = 9$, $H_4 = 53/2$, $H_5 = 149/2$, $H_6 = 827/4$ (\id{Schedule.H\_values}).

At completion, $P \asymp N^{-a_f}$, $N' = O(N^{1-a_f})$, and $D + M = \wtO(N^{1-a_f-g})$, so~\eqref{eq:hhtt-sparse-cost} costs $\wtO(N^{1-a_f-g/2})$ per overwrite trial; multiplying by $J = \wtO(N^{a_f})$ gives total seed length and local bit-evaluation time $\wtO(N^{1 - g/2})$ (\id{Schedule.seed\_exponent}).

\begin{proof}[Proof of Theorem~\ref{thm:full-table} and Corollary~\ref{cor:matched-111}]
Given $0 \le \delta < 1/H_d$ and $\beta$ satisfying~\eqref{eq:full-beta}, we have $2(1 - \beta) < (1 - H_d \delta)/(H_d + 1)$, so we may choose a rational $g$ strictly between them (\id{Schedule.full\_region}).
Then $1 - g/2 < \beta$ and $H_d(\delta + g) + g < 1$.
Hardwiring the PRG seed of length $\wtO(N^{1 - g/2})$ into the local bit evaluator and simulating the multitape bit evaluation by a fan-in-two Boolean circuit with $O(T \log T)$ gate overhead (as in \citealp[Section~6.4]{HHTT21}) gives every output table a circuit of size $\wtO(N^{1 - g/2}) \le \lfloor N^\beta \rfloor$ eventually; storing the seed and printing all $N$ bits sequentially in polynomial total time gives $Kt(x) = \wtO(N^{1 - g/2}) + O(m) \le \lfloor N^\beta \rfloor$ eventually.
This supplies the hypothesis \id{FullConstruction} of \id{MainTheorem.lean}.
By Lemma~\ref{lem:counting}(a)--(b), both $\MCSP$ (through $\lfloor N/(2m) \rfloor$, covering both $\lfloor N/(2m) \rfloor$ and $\lfloor N/(2m) \rfloor + 1 \ge \lceil N/(2m) \rceil$) and $\MKtP$ (through $N/2 - 1$) have at most $2^{\lfloor 3N/4 \rfloor}$ exceptions for $m \ge 32$, so uniform $N$-bit strings fail the NO promise with probability at most $2^{-N/4} \le 2^{-(\kappa m + 3)}$ eventually.
Applying Lemma~\ref{lem:vote-contradiction} (mechanized by \id{full\_table}, \id{matched\_depth\_three}, and \id{matched\_depth\_three\_ceil}) rules out every $\Vote_\kappa \circ \THR^d$ solver (including single outputs and $\MAJ \circ \THR^d$).
For Corollary~\ref{cor:matched-111}, at $d = 3$, $\beta = 1 - 10^{-6}$, and $\delta = 0.11$, the explicit witness $g = 0.0008$ satisfies $2(1-\beta) = 2\times 10^{-6} < g$ and $H_3(\delta + g) + g = 9(0.1108) + 0.0008 = 0.998 < 1$ (\id{Schedule.matched\_witness}).
\end{proof}

\paragraph{Derivation of the retuned HHTT baseline in Table~\ref{tab:hhtt-comparison}.}
To compare fairly beyond HHTT's printed decision excess $b_d = 1/(8\cdot 50^d)$ (and direct generator excess $2b_d$), one can retune \citet[Proposition~6.11, Theorems~6.21 and~6.24]{HHTT21} at fixed depth $d$, wire budget $N^{1+\delta}$, density $p = N^{-a}$, and inverse-polynomial error.
With their exponent $\tau = 40^{-(d-1)}$, their restriction gives support $\wtO(pN)$, variable cap $\wtO(p^{1+\tau} N^{1+\delta} + p^{-4})$, LTF cap $O_d(p^{-2})$, and mask cost $\wtO(p^{-1})$.
Multiplying~\eqref{eq:hhtt-sparse-cost} and the mask cost by $J = \wtO(1/p)$ yields local bit time with exponent $\max(1 + (\delta - a\tau)/2,\, (1 + 5a)/2,\, 2a)$.
Fitting this strictly below $1 - b_d$ requires $a < (1 - 2b_d)/5$ and $\delta < a\tau - 2b_d$, giving the derived retuned strict limit $\Delta_{\mathrm{old},d} = \tau(1 - 2b_d)/5 - 2b_d$ reported in Table~\ref{tab:hhtt-comparison} (\id{Schedule.matched\_three}).

\section{Preliminary Restriction and Refined Singleton Erasure}
\label{sec:preliminary}

In Theorem~\ref{thm:full-table}, the PRG overwrites the entire $N$-bit cube.
Because a meta-complexity gap lower bound only needs \emph{one} large subcube whose exterior admits a short description, we can instead spend the first layer on a single affine-prefix mask with an ROBP-fooled exterior and an explicit list of erased live coordinates.

\subsection{The Preliminary-Restriction Column (\texorpdfstring{$J_d$}{J\_d}) and the \texorpdfstring{$N^{1.12}$}{N\textasciicircum\{1.12\}} Bound}
\label{sec:prelim-base}

Fix $d \ge 3$, $0 \le \delta$, and a rational thinning exponent $u$ with $2\delta < u < 1$.
Take dyadic $p \asymp N^{-u}$, $M_0 = pN$, and sample an affine-prefix mask over $\Bit^m$ (Section~\ref{sec:robp}) together with an independent single-LTF PRG exterior of accuracy $\eta = N^{-B}$ ($B$ sufficiently large).
Conditional on the mask, every exact-activity event or shifted-window event ($t = C' \sqrt{m}$) of a bottom gate is an interval in its fixed exterior score, so transferring its first moment from fair bits to the ROBP exterior adds only $O(\eta)$ per gate.
We compute the expected live incidence of active multi-input bottom gates under fair exterior bits:
\begin{itemize}
  \item For $f_g < 1/p$, multiplying~\eqref{eq:ranked-act} by $T_g \ind[T_g \ge 2] \le 2(T_g - 1) \ind[T_g \ge 2]$ yields $2\sum_{i \ne k} Z_i Z_k / \sqrt{i}$, whose expectation under~\eqref{eq:affine-law} is $O(p^2 f_g^{3/2}) \le O(f_g p^{3/2})$.
  \item For $f_g \ge 1/p$, multiplying~\eqref{eq:window-poly} (at $q = p$) by $T_g = \sum_k Z_k$ and separating the diagonal $k = i$ from distinct pairs $k \ne i$ yields expectation $O(t p f_g \sqrt{p} + t \sqrt{p} + t p f_g \sqrt{p}) = O(t f_g p^{3/2})$ (using $\sum_{i \le r} i^{-1/2} + \sum_{i > r} w_i^2 / (\sqrt{p} L^2) = O(1/\sqrt{p})$ and $p f_g \ge 1$).
\end{itemize}
Summing over all bottom gates bounds the expected total live support of active multi-input gates (small exact plus large near-cutoff) by $\wtO(W p^{3/2})$.
Meanwhile, by~\eqref{eq:act-moments} on $T_g = 1$, the expected outgoing multiplicity of active singletons is $O(W\sqrt{p})$.
By Markov's inequality, there exists a single common affine mask and simple exterior achieving both bounds up to constants simultaneously.

Now erase all live positions belonging to any surviving active multi-input gate, recording their indices and bit values in an explicit exception list of size
\begin{equation}
\label{eq:exception-list}
  \wtO\!\big(N^{1 + \delta - 3u/2}\big) \;=\; o(M_0) \qquad (\text{since } u > 2\delta).
\end{equation}
Before erasure, the off-window replacement indicators of the remaining large-support gates have summed uniform expectation at most $W e^{-t^2/2} \le N^{-C''}$.
By averaging over assignments to the erased positions, fix one assignment preserving this $N^{-C''}$ mean error on the remaining free cube of dimension $M = (1 - o(1))M_0$, while retaining $M_0$ nominal indices and ignoring overwritten entries.
Note an essential interface point identified in our Lean audit (\id{P2L1}~\S1.2): because later overwrite restrictions could distort the conditional expectation of a single flag, we do \emph{not} carry preliminary replacement flags inside the overwrite hybrid.
Instead, we fold the circuit into an approximate depth-$(d-1)$ network $\widetilde{C}$ on the free cube with $r \le W$ single-LTF error flags of total fair mean $\tau \le N^{-C''}$, apply the residual depth-$(d-1)$ sparse-support overwrite generator of Section~\ref{sec:full-table} to fool both $\widetilde{C}$ and each error flag individually (padding each single-LTF flag by identities to depth $d - 1$), and transfer the approximation error \emph{outside} the overwrite hybrid via the triangle inequality (\id{approx\_flag\_transfer}, \id{Filling.approx}, \id{Reduction.fromApprox}): if the residual generator fools $\widetilde{C}$ and each flag to error $\varepsilon$, then it fools the true restricted circuit to error $\varepsilon + 2\tau + r\varepsilon$.

For the remaining $d - 1$ layers, the starting state is $(a, q, b) = (u, \delta + u/2 + g, 0)$ (since current incidence dropped to $1 + \delta - u/2$ while the upper-layer budget remains $W$).
Iterating~\eqref{eq:H-step-intro} $d - 3$ times and imposing~\eqref{eq:terminal-test} yields a residual overwrite generator of factor $\wtO(N^{a_f - u})$ (starting from $M_0$ coordinates), hence seed length and local bit time $\wtO(N^{1 - u - g/2})$.
Combining the exception list~\eqref{eq:exception-list} (implemented by equality tests in a circuit or linear scan in a printer), the affine map, the simple exterior, and the residual generator yields complete-table description cost below $N^\beta$ whenever
\begin{equation}
\label{eq:prelim-cond}
  \max\!\big(0,\; 1 + \delta - 3u/2,\; 1 - u - g/2\big) \;<\; \beta \;<\; \gamma \;<\; 1 - u.
\end{equation}
Sending $u \downarrow 2\delta$ and $g \downarrow 0$ maps $(u, \delta + u/2 + g, 0) \to \delta \cdot (2, 2, 0)$, so the feasible region over variable cutoffs $(\beta, \gamma)$ is precisely $0 \le \delta < 1/J_d$ (\id{Schedule.preliminary\_limit}), yielding $J_3 = 8, J_4 = 23, J_5 = 64, J_6 = 355/2$ (\id{Schedule.J\_values}) and proving Theorem~\ref{thm:preliminary}(a).
Table~\ref{tab:depth-recurrence} collects the exact rational recurrence values $H_d$ and $J_d$ and their strict limiting wire powers across depths $d = 2, \dots, 6$.

\begin{table}[t]
\centering
\caption{Exact full-table ($H_d$) and preliminary-restriction ($J_d$) recurrences and strict limiting physical wire powers across real depths $d = 2, \dots, 6$ (\id{Schedule.H\_values}, \id{Schedule.J\_values}, \id{Schedule.full\_powers}, \id{Schedule.preliminary\_powers}). Every wire power $1 + 1/H_d$ and $1 + 1/J_d$ is a strictly excluded upper boundary of its respective schedule.}
\label{tab:depth-recurrence}
\small
\begin{tabular}{@{}r r r r r@{}}
\toprule
Real depth $d$ & $H_d$ & Full-table ceiling $1 + 1/H_d$ & $J_d$ & Preliminary ceiling $1 + 1/J_d$ \\
\midrule
$2$ & $3$ & $4/3 \approx 1.333333$ & --- & --- \\
$3$ & $9$ & $10/9 \approx 1.111111$ & $8$ & $9/8 = 1.125000$ \\
$4$ & $53/2$ & $55/53 \approx 1.037736$ & $23$ & $24/23 \approx 1.043478$ \\
$5$ & $149/2$ & $151/149 \approx 1.013423$ & $64$ & $65/64 = 1.015625$ \\
$6$ & $827/4$ & $831/827 \approx 1.004837$ & $355/2$ & $357/355 \approx 1.005634$ \\
\bottomrule
\end{tabular}
\end{table}
At $d = 3$,~\eqref{eq:terminal-test} simplifies to $3\delta + \frac{5}{2} u + 4g < 1$.
For the fixed promise $[N^{0.749}, N^{0.7495}]$, eliminating $g > 2(1 - u - \beta)$ and maximizing over $u$ gives the exact unmodified strict limit $\delta < 493/4000 = 0.12325$ (\id{Schedule.original\_fixed\_limit}); the explicit witness $(\delta, u, g) = (0.12, 0.25, 0.003)$ gives list exponent $0.745$, seed $0.7485$, dimension $0.75$, and terminal cost $0.997 < 1$ (\id{preliminary\_depth\_three}).

\subsection{Refined Singleton Erasure and Algebraic Barriers to Small Cutoffs}
\label{sec:prelim-refined}

To prove Theorem~\ref{thm:preliminary}(b), refine the preliminary stage at $d = 3$ by choosing a support cutoff $F = N^\alpha$ with $\delta + u/2 < \alpha < u$ and \emph{also erasing the unique live position of every active singleton whose original support exceeds $F$}.
Because there are at most $W/F$ gates with $f_g > F$, Lemma~\ref{lem:ranked-act} bounds the expected number of erased singleton positions by $O(W\sqrt{p}/F) = O(N^{1 + \delta - u/2 - \alpha})$, which dominates the multiple-erasure list $W p^{3/2}$ since $\alpha < u$.
Every retained active singleton now has original support $f_g \le F$, so its activation probability is $O(p\sqrt{f_g}) = O(p\sqrt{F})$ by~\eqref{eq:act-moments}, reducing the outgoing incidence entering the middle layer from $W\sqrt{p}$ down to $O(W p \sqrt{F}) = O(N^{1 + \delta - u + \alpha/2})$.
The remaining depth-$2$ terminal round starts with read exponent $q = \delta + \alpha/2 + g$, giving sufficient conditions
\begin{equation}
\label{eq:refined-cond}
  u + 3\delta + \frac{3}{2}\alpha + 4g \;<\; 1,
  \qquad
  \max\!\big(1 + \delta - u/2 - \alpha,\; 1 - u - g/2\big) \;<\; \beta \;<\; \gamma \;<\; 1 - u.
\end{equation}
Sending $\alpha \downarrow \delta + u/2$ gives $\frac{7}{4} u + \frac{9}{2}\delta + 4g < 1$, which preserves the strict wire ceiling $\delta < 1/8$ while lowering the infimum of $\beta$ over variable cutoffs from $(3 + 6\delta)/5$ down to $(3 + 18\delta)/7$ (for example, at $\delta = 0.05$, taking $(u, \alpha, g) = (0.43, 0.27, 0.002)$ yields list $0.565$, seed $0.569$, and dimension $0.57$).
On the fixed gap $[N^{0.749}, N^{0.7495}]$, eliminating $\alpha > 1 + \delta - u/2 - \beta$ and $g > 2(1 - u - \beta)$ gives the exact strict ceiling
\[
  \delta \;<\; \frac{\frac{19}{2}\beta + \frac{31}{4}(1 - \gamma) - \frac{17}{2}}{9/2} \;=\; \frac{99}{800} \;=\; 0.12375
\]
(\id{Schedule.refined\_fixed\_limit}, \id{refined\_depth\_three}), witnessed at $\delta = 0.1235$ by $(u, \alpha, g) = (0.25045, 0.2494, 0.0012)$ (list $0.748875$, seed $0.74895$, dimension $0.74955$, terminal cost $0.99985 < 1$).

\begin{remark}[Why exception lists alone cannot reach polylogarithmic cutoffs]
\label{rem:list-barrier}
Two algebraic obstructions block pushing~\eqref{eq:prelim-cond} or~\eqref{eq:refined-cond} to small $\beta$.
First, even at $\delta = 0$, the terminal constraint forces $1 - u - g/2 > 3/5$ (or $> 3/7$ after singleton erasure).
Second, applying the exception-list trick twice at thinning rates $p = N^{-u}$ and $q = N^{-v}$ yields final dimension $N^{1 - u - v}$ and two exception lists of exponents $1 + \delta - 3u/2$ and $1 + \delta - u/2 - 3v/2$; fitting both below $1 - u - v$ requires $v < u/2 - \delta$ and $v > u + 2\delta$, which are incompatible even at $\delta = 0$.
The next section obtains polylogarithmic YES cutoffs by keeping this list out of the description.
\end{remark}

\section{Unrestricted Sharing at Polylogarithmic Cutoffs: Vote Route}
\label{sec:doorb-vote}

We now prove Theorem~\ref{thm:doorb}(a) and the vote/majority parts of Corollary~\ref{cor:doorb-witnesses}.
Fix a padded depth-three threshold DAG $C$ of total physical wire budget $W = O(N^{1+\delta})$ (Remark~\ref{rem:dag-norm}), and assign every bottom gate $g$ the incoming-plus-outgoing price (cf.~\citealp{HK26Paper1})
\[
  \pi_g \;=\; \wires(B_g) + D_g,
\]
where $D_g$ is the total physical multiplicity with which $g$ feeds the middle layer.
Then $\sum_g \pi_g \le W$ and the nonzero support size $f_g$ of $g$ satisfies $f_g \le \wires(B_g) \le \pi_g$.

\subsection{The Common First Pass: Price-Split Marking}
\label{sec:first-pass}

Fix rationals $\delta \ge 0$, $a > 0$, and $\ell \in (0, 1)$ satisfying
\begin{equation}
\label{eq:pass1-cond}
  3\ell + 2\delta \;<\; 1.
\end{equation}
Put $d_1 = \lfloor \ell m \rfloor$, $M = 2^{d_1}$, $p = M / N \asymp N^{\ell - 1}$, and $F = N^{2a}$.
Sample an affine-prefix mask on $\Bit^m$ of exact live size $M$ (Section~\ref{sec:robp}) and an independent single-LTF PRG exterior of accuracy $\eta_1 = N^{-B}$ (with $B$ chosen sufficiently large after the fixed rational parameters).

\begin{lemma}[Common first pass; \id{Bottom.price\_split}, \id{first\_pass}, \id{FirstStage.trace\_bound}]
\label{lem:first-pass}
Under~\eqref{eq:pass1-cond} and $B$ sufficiently large, for all sufficiently large $m$ there exists a common affine mask $S_1 \subseteq \Bit^m$ of size $M = 2^{\lfloor \ell m \rfloor}$ and simple exterior word $x_1$ such that:
\begin{enumerate}
  \item[(a)] Every bottom gate has at most one live input that can affect its output (zero active multi-input bottom gates), so every bottom gate collapses to a constant or a single literal on $S_1$.
  \item[(b)] Letting $B_0 \subseteq [M]$ be the union of the single surviving sites of all active singleton bottom gates with price $\pi_g > F$, and putting $U = [M] \setminus B_0$, every middle gate folds to an ordinary real LTF on $[M]$ satisfying
  \begin{equation}
  \label{eq:pass1-bounds}
    |B_0| \;\le\; H_1 \;:=\; K_1 N^{\ell + \delta - a},
    \qquad
    I \;=\; \sum_j \big|\supp(M_j) \cap U\big| \;\le\; I_1 \;:=\; K_1 N^{\ell + \delta + a}
  \end{equation}
  for a constant $K_1$ depending only on the wire multiplier.
\end{enumerate}
\end{lemma}

\begin{proof}
For every bottom gate $g$, conditional on the mask, exact activity (and active multiplicity $\ge 2$) is a single interval in its fixed exterior score, so replacing fair exterior bits by the independent ROBP exterior adds at most $2\eta_1$ per gate (once per gate, prior to weighting by $D_g$ or counting marks).
By Lemma~\ref{lem:ranked-act} and~\eqref{eq:affine-law}:
\begin{itemize}
  \item \emph{Active multiples:} $\E[\sum_g \ind[g \text{ active}, T_g \ge 2]] \le \sum_g (4 f_g p^{3/2} + 2\eta_1) \le 4 W p^{3/2} + 2 W \eta_1 = O(N^{(3\ell + 2\delta - 1)/2} + W\eta_1) = o(1)$ by~\eqref{eq:pass1-cond}.
  \item \emph{Expensive marks ($\pi_g > F$):} Each expensive active singleton contributes at most one site to $B_0$ (\id{marked\_le}), and $\sqrt{f_g} \le \pi_g / \sqrt{F}$ since $f_g \le \pi_g$ and $\pi_g > F$.
  Thus $\E[|B_0|] \le \sum_{\pi_g > F} (4 p \sqrt{f_g} + 2\eta_1) \le 4 W p / \sqrt{F} + 2 W \eta_1 = O(N^{\ell + \delta - a})$.
  \item \emph{Cheap outgoing occurrences ($\pi_g \le F$):} Each cheap active singleton has $\sqrt{f_g} \le \sqrt{F}$ and contributes at most $D_g$ occurrences to middle gates.
  Because every nonzero unmarked middle coordinate in $\supp(M_j) \cap U$ must be supplied by at least one cheap active literal (if an expensive gate also hit that site, the site lies in $B_0$ and not in $U$), the unmarked middle incidences inject into the cheap paid pins (\id{FirstStage.Tracing}, \id{trace\_bound}), giving
  \[
    \E[I] \;\le\; \sum_{\pi_g \le F} D_g (4 p \sqrt{f_g} + 2\eta_1) \;\le\; 4 W p \sqrt{F} + 2 W \eta_1 \;=\; O(N^{\ell + \delta + a}).
  \]
\end{itemize}
Choosing $K_1$ sufficiently large so that the sum of the active-multiple mean and the normalized means of $|B_0|/H_1$ and $I/I_1$ is strictly below $1$ (\id{FirstStage.Ready}), averaging yields one common draw $(S_1, x_1)$ with zero active multiples and~\eqref{eq:pass1-bounds}.
\end{proof}

Crucially,~\eqref{eq:pass1-bounds} places \emph{no cap whatsoever} on how many middle gates read a marked coordinate in $B_0$.

\subsection{Second Pass Avoiding Marks and Exact Conditioning Order}
\label{sec:vote-pass2}

Freeze the successful first-pass outcome $(S_1, x_1)$ from Lemma~\ref{lem:first-pass}, defining the pass-$1$ subcube $\mathcal{F}_1$ (\id{FirstStage.face1}) of dimension $M = 2^{d_1}$; now $B_0$, $U = [M] \setminus B_0$, and all folded middle LTFs $M_j$ on $[M]$ are completely deterministic constants.
Fix a rational $\lambda$ with $\gamma < \lambda < \ell$, put $d_2 = \lfloor \lambda m \rfloor$, $L = 2^{d_2}$, and $q = L / M \asymp N^{\lambda - \ell}$.
Draw an independent second affine-prefix mask $Q \subseteq [M]$ of exact size $L$ together with an independent single-LTF PRG exterior $x_2$ on $[M]$ of accuracy $\eta_2 = N^{-B}$.
Let $E = \{Q \cap B_0 = \varnothing\}$ be the event that $Q$ avoids all marked sites, and let $A_j$ be the event that middle gate $M_j$ is active with at least two live inputs in $Q$.

\begin{lemma}[Unconditional marked-column comparison; \id{Middle.marked\_comparison}, \id{second\_pass}]
\label{lem:marked-comp}
Under the independent second mask $Q$ and ROBP exterior $x_2$ on $[M]$,
\begin{equation}
\label{eq:pass2-vote}
  \Prb[E^c] \;\le\; q |B_0|,
  \qquad
  \E\!\left[\ind[E] \sum_j \ind[A_j]\right] \;\le\; 4 I q^{3/2} + 2 W \eta_2.
\end{equation}
\end{lemma}

\begin{proof}
The first inequality is a union bound over $B_0$ using~\eqref{eq:affine-law}.
For the second inequality, the order of conditioning is essential (conditioning the PRG on its values at $B_0$, deleting marked columns, or asserting pair independence conditional on $E$ would each be invalid; cf.\ Section~\ref{sec:lean} and \id{TC0C5\_4}~\S4.1).
Fix any middle gate $j$ and let $f'_j = |\supp(M_j) \cap U|$ be its unmarked support size, ranked in decreasing order of absolute unmarked weights.
For any mask $Q$, define the nonnegative mask functional
\[
  H_j(Q) \;=\; \min\!\left(2 \sum_{i=1}^{f'_j} \frac{\ind[u_i \in Q]}{\sqrt{i}},\; 2 \sum_{i=1}^{f'_j} \frac{\ind[u_i \in Q]}{\sqrt{i}} \sum_{k \ne i} \ind[u_k \in Q]\right).
\]
Now proceed in three strict steps:
\begin{enumerate}
  \item \emph{Fair exterior conditioned on $Q \in E$ and marked signs $b$:} Fix a mask $Q \in E$ and temporarily draw a truly uniform exterior $Y \sim \mathcal{U}$ on $[M]$.
  Condition on any fixed assignment $b$ to the marked coordinates $B_0$ (all of which are exterior because $Q \cap B_0 = \varnothing$).
  The marked terms $\sum_{v \in B_0} w_{j,v} b_v$ simply shift the cutoff of $M_j$ to a deterministic real number $\theta_j(b)$, while the remaining exterior coordinates $U \setminus Q$ stay independent uniform signs.
  Because $Q \subseteq U$, the live inputs of $M_j$ lie wholly in $\supp(M_j) \cap U$, so Lemma~\ref{lem:ranked-act} gives $\Prb_{\mathcal{U}}[A_j \mid Q, b] \le H_j(Q)$ uniformly in $b$.
  Averaging out $b$ under $\mathcal{U}$ yields $\Prb_{\mathcal{U}}[A_j \mid Q] \le H_j(Q)$.
  \item \emph{Unconditional transfer to the ROBP exterior $\mathcal{P}$:} Still holding $Q \in E$ fixed, return to the \emph{full} fixed score of $M_j$ on $[M] \setminus Q$, \emph{including all marked columns in $B_0$}.
  Exact activity $A_j$ is either empty (if $|Q \cap \supp(M_j)| < 2$) or a single half-open interval in that full exterior score (equivalently, setting live coefficients to zero).
  Since the PRG exterior $x_2 \sim \mathcal{P}$ is independent of $Q$ and fools every single LTF on $[M]$ to error $\eta_2$, two one-sided halfspace comparisons give
  \[
    \Prb_{\mathcal{P}}[A_j \mid Q] \;\le\; \Prb_{\mathcal{U}}[A_j \mid Q] + 2\eta_2 \;\le\; H_j(Q) + 2\eta_2.
  \]
  \item \emph{Integrate over the original mask law:} Multiply by $\ind[E]$ and average over the unconditioned mask $Q$.
  Since $H_j(Q) \ge 0$, dropping $\ind[E] \le 1$ from $\E_Q[\ind[E] H_j(Q)] \le \E_Q[H_j(Q)]$ restores the exact affine pair moments~\eqref{eq:affine-law}, giving $\E_Q[H_j(Q)] \le 4 \min(q\sqrt{f'_j}, q^2 (f'_j)^{3/2}) \le 4 f'_j q^{3/2}$.
  Summing over all $j$ yields $\E[\ind[E] \sum_j \ind[A_j]] \le 4 I q^{3/2} + 2 W \eta_2$. \qedhere
\end{enumerate}
\end{proof}

\subsection{Feasible Region \texorpdfstring{$14\delta + 15\gamma < 1$}{14 delta + 15 gamma < 1} and Proof of Theorem~\ref{thm:doorb}(a)}
\label{sec:vote-region}

\begin{lemma}[Exact open region for Candidate~V; \id{UnrestrictedRegions.vote\_region}]
\label{lem:V-region}
For rationals $\delta \ge 0$ and $\gamma > 0$, there exist rationals $a > 0$ and $\gamma < \lambda < \ell < 1$ satisfying the strict sufficient system
\begin{equation}
\label{eq:V-system}
  3\ell + 2\delta \;<\; 1, \qquad a \;>\; \delta + \lambda, \qquad \ell \;>\; 3\lambda + 2\delta + 2a
\end{equation}
if and only if $14\delta + 15\gamma < 1$.
\end{lemma}

\begin{proof}
Given~\eqref{eq:V-system}, $a > \delta + \lambda$ implies $\ell > 3\lambda + 2\delta + 2(\delta + \lambda) = 5\lambda + 4\delta$, so $15\lambda + 12\delta < 3\ell < 1 - 2\delta$, hence $14\delta + 15\gamma < 14\delta + 15\lambda < 1$.
Conversely, if $14\delta + 15\gamma < 1$, pick $\lambda > \gamma$ with $14\delta + 15\lambda < 1$, so $5\lambda + 4\delta < (1 - 2\delta)/3$; choose $\ell$ strictly inside that open interval and then choose $a > \delta + \lambda$ sufficiently close to $\delta + \lambda$ that $3\lambda + 2\delta + 2a < \ell$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:doorb}(a) and Corollary~\ref{cor:doorb-witnesses}(b)--(c)]
Given $14\delta + 15\gamma < 1$, pick $(a, \ell, \lambda)$ from Lemma~\ref{lem:V-region}.
In Lemma~\ref{lem:marked-comp}, $q |B_0| = O(N^{\lambda + \delta - a}) = o(1)$ and $I q^{3/2} = O(N^{(3\lambda + 2\delta + 2a - \ell)/2}) = o(1)$.
Choosing $B$ sufficiently large that $2W\eta_2 = o(1)$ and $B > \kappa + 1$, the sum $\Prb[E^c] + \E[\ind[E]\sum_j \ind[A_j]]$ is strictly less than $1$ eventually, so there exists a common second affine mask $Q$ and exterior $x_2$ with $Q \cap B_0 = \varnothing$ and zero active multi-input middle gates (\id{VoteStage.select}).

Composing $\mathcal{F}_1$ with $(Q, x_2)$ defines the exact final subcube $\mathcal{F}_{\mathrm{fin}}$ (\id{VoteStage.finalFace}) of dimension $L = 2^{\lfloor \lambda m \rfloor} \ge \frac{1}{2} N^\lambda$ (\id{Subcube.comp\_fill}).
On $\mathcal{F}_{\mathrm{fin}}$, every middle gate is a constant or single literal, so every node of the three-layer circuit $C$ collapses to a single real LTF on $[L]$ (\id{VoteFold}).
Sample a third independent ROBP single-LTF PRG on $[L]$ of accuracy $\eta_3 = N^{-B} \le 2^{-(\kappa m + 3)}$.
For the chosen measure, use its stream implementation from Proposition~\ref{prop:compilers}. Every table assembled from the two affine maps and three ROBP sources then has complexity strictly below $s_1(m)$.
Meanwhile, by Lemma~\ref{lem:counting}, the number of tables of complexity at most $s_2(m) = \lceil N^\gamma \rceil$ (counting through $s_2$ \emph{inclusively}) is at most $2^{O(m N^\gamma)}$ for $\MCSP$ and $\MFSP$ and $2^{\lceil N^\gamma \rceil + 1}$ for $\MKtP$ and $\MKTP$; since $\gamma < \lambda$, the non-NO fraction on $\mathcal{F}_{\mathrm{fin}}$ is $2^{-\Omega(N^\lambda)} \le 2^{-(\kappa m + 3)}$ eventually (\id{entropy\_room}).
Applying Lemma~\ref{lem:vote-contradiction} rules out every signed integer vote of mass $\le N^\kappa$ (mechanized conditionally via \id{unrestricted\_vote\_thr3\_polylog} and \id{vote\_transfer\_strict} for strict rejection $K > \lceil N^\gamma \rceil$).

For Corollary~\ref{cor:doorb-witnesses}(b)--(c), Table~\ref{tab:doorb-witnesses} records the exact interior witnesses at $(\delta, \gamma) = (0.070, 0.001)$ and $(0.034, 0.034)$.
For charged $\MAJ^4$ at $w_{\mathrm{total}} = w_B + w_M + w_T + \sum_j \uses_{\MAJ}(j) \le c N^{1.070}$, we have both $w_B + w_M + w_T \le c N^{1.070}$ and $\mass(\MAJ) = \sum_j \uses_{\MAJ}(j) \le c N^{1.070} \le N^2$ eventually, so applying the $\kappa = 2$ vote bound rules out every $\MAJ \circ \THR^3$ and $\MAJ^4$ solver within the combined physical wire budget (\id{unrestricted\_maj4\_1070}).
\end{proof}

\section{Single-Output Depth-Three Thresholds via Opposite Strings}
\label{sec:doorb-single}

Candidate~V required $a > \delta + \lambda$ so the second mask could miss $B_0$ entirely, costing $15\gamma$ in~\eqref{eq:region-V} and preventing $\gamma = 0.1$ even at $\delta = 0$.
For a \emph{single} real output node $j^*$ of the third layer (Theorem~\ref{thm:doorb}(b), Candidate~T), we allow marked coordinates from $B_0$ to survive into the second mask $Q$ (needing only $a > \delta$) and use a two-step linearization and opposite-strings argument that exploits the odd symmetry of a single real threshold.

\subsection{All-Pivots Shifted-Window Filter and Linearization}
\label{sec:single-pivots}

Start from the same successful first-pass outcome $(S_1, x_1)$ of Lemma~\ref{lem:first-pass} (subcube $\mathcal{F}_1$, marked set $B_0$, unmarked set $U = [M] \setminus B_0$, unmarked incidence sum $I \le K_1 N^{\ell + \delta + a}$), assuming only $a > \delta$ (so $|B_0| = o(M)$) and $3\ell + 2\delta < 1$.
Fix $\gamma < \lambda < \ell$, put $d_2 = \lfloor \lambda m \rfloor$, $L = 2^{d_2}$, $q = L/M \asymp N^{\lambda - \ell}$, and draw an independent second affine-prefix mask $Q \subseteq [M]$ of exact size $L$ and independent ROBP single-LTF exterior $x_2$ on $[M]$ of accuracy $\eta_2 = N^{-B}$.
We do \emph{not} impose $Q \cap B_0 = \varnothing$.

Put $t_0 = C\sqrt{\ln N}$ with $C^2/2 > 1 + \delta + 2$.
For a realized draw $(Q, x_2)$, call the positions in $Q \cap U$ \emph{initially good}.
For each middle gate $M_j$ touching at least one initially good position, test \emph{every} candidate pivot $i \in \supp(M_j) \cap (Q \cap U)$:
\begin{quote}
  For each sign $d \in \{-1, +1\}$, fix $x_i = d$ (shifting the cutoff $\theta_j$ deterministically by $-d w_{j,i}$), and test whether the remaining live norm $v_{j,-i} = (\sum_{k \in Q \setminus \{i\}} w_{j,k}^2)^{1/2}$ and full fixed exterior score $X_j = \sum_{k \notin Q} w_{j,k} (x_2)_k$ (including all marked coordinates!) satisfy either $v_{j,-i} = 0$ or $|X_j - (\theta_j - d w_{j,i})| > t_0 v_{j,-i}$.
  Say branch $(j, i, d)$ \emph{passes} if this holds, and \emph{fails} otherwise.
\end{quote}
\begin{itemize}
  \item If \emph{some} pivot $i \in \supp(M_j) \cap (Q \cap U)$ passes \emph{both} branches $d = -1$ and $d = +1$ (picking the lexicographically first such $i$), replace $M_j$ by the unary function $u_j(x_i) \in \{0,1\}$ returning the fixed-score constant of branch $d$ when $x_i = d$, and record up to two single-LTF error flags (one per branch with $v_{j,-i} > 0$, testing whether the remaining live bits flip $M_j$ from its branch constant on $x_i = d$, omitting the guard on $x_i$ so the flag is a single LTF that only over-counts errors).
  \item If \emph{every} candidate $i \in \supp(M_j) \cap (Q \cap U)$ fails at least one branch, keep $M_j$ \emph{exact} (zero flags) and add \emph{all} initially good positions $\supp(M_j) \cap (Q \cap U)$ to the newly marked set.
\end{itemize}
Gates touching no initially good positions remain exact.
Let $Z \subseteq Q$ be the union of old live marks $Q \cap B_0$ and all newly marked positions from failed middle gates, and let $G = Q \setminus Z$ be the surviving \emph{good} coordinates.

\begin{lemma}[All-pivots bad-coordinate bound and surrogate linearization; \id{PivotStage.expected\_bad}, \id{Surrogate.linearization}]
\label{lem:pivot-linearize}
Under the independent second mask $Q$ and ROBP exterior $x_2$:
\begin{enumerate}
  \item[(a)] $\E[|Z|] \le q |B_0| + 2 I q (C_1 t_0 \sqrt{q} + 2\eta_2)$.
  \item[(b)] Whenever $a > \delta$ and $\ell > \lambda + 2\delta + 2a$ (with $B$ sufficiently large), $\E[|Z|] = o(L)$, so there exists a common draw $(Q, x_2)$ with $|Z| = o(L)$ (in particular $2|Z| < L$, leaving $|G| = (1 - o(1))L$).
  \item[(c)] On the resulting composed subcube $\mathcal{F}_{\mathrm{fin}}$ (\id{PivotStage.finalFace}) of dimension $L$, writing sign inputs $y = (y_G, y_Z) \in \{-1,+1\}^G \times \{-1,+1\}^Z$, the top output $C_{j^*}(y)$ admits an approximating surrogate
  \begin{equation}
  \label{eq:surrogate}
    \widetilde{C}(y) \;=\; \ind\!\big[L_{\mathrm{lin}}(y_G) + b(y_Z) \;\ge\; 0\big],
  \end{equation}
  where $L_{\mathrm{lin}}(y_G) = \sum_{i \in G} \alpha_i y_i$ is a fixed \emph{homogeneous linear} functional independent of $y_Z$, $b : \{-1,+1\}^Z \to \R$ is an arbitrary real function of $y_Z$, and there exists a family of $r \le 2W$ single-LTF error flags $F_1, \dots, F_r : \{-1,+1\}^L \to \{0,1\}$ such that
  \[
    \big|\widetilde{C}(y) - C_{j^*}(y)\big| \;\le\; F(y) \;:=\; \sum_{t=1}^r F_t(y) \qquad (\forall y \in \{-1,+1\}^L),
  \]
  with $\E_{y \sim \{-1,+1\}^L}[F(y)] \le 2W e^{-t_0^2/2}$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(a), each old mark in $B_0$ enters $Q$ with probability $q$, giving $\E[|Q \cap B_0|] \le q |B_0|$.
Crucially, an initially good incidence $(j, i)$ is charged to $Z$ \emph{only if every pivot of $M_j$ failed}, which in particular implies that \emph{$(j, i)$ itself} failed at least one of its two shifted branches $d \in \{-1, +1\}$ (\id{PivotStage.charge\_bound}).
(Trying only a single distinguished pivot and charging its failure to other incidences would fail, e.g., on $[x_1 + 8x_2 + x_3 \ge 0]$ when pivoting on $x_1$ instead of $x_2$.)
Fix any unmarked incidence $(j, i)$ and branch $d \in \{-1, +1\}$.
First expose the event $i \in Q$ (probability $q$).
Conditional on $i \in Q$, by~\eqref{eq:affine-law} every other coordinate $k \ne i$ in $[M]$ still has live marginal probability $(L - 1)/(M - 1) \le q$.
Applying Lemma~\ref{lem:window-conc}(b) to the remaining support $\supp(M_j) \setminus \{i\}$ (including all marked coordinates!) with deterministic shifted cutoff $\theta_j - d w_{j,i}$ bounds the fair-exterior failure probability given $i \in Q$ by $C_1 t_0 \sqrt{q}$.
Since for every fixed mask $Q \ni i$ the shifted-window failure event is a single interval in the full exterior score $X_j$, transferring to the independent ROBP exterior $x_2$ adds at most $2\eta_2$ (\id{PivotStage.fail\_mean}).
Summing over both $d \in \{-1, +1\}$ and all $I$ unmarked incidences proves~(a).

For~(b), dividing $\E[|Z|]$ by the fixed dimension $L = qM$ yields relative bad fraction
\[
  \frac{\E[|Z|]}{L}
  \;=\; O\!\Big(\frac{|B_0|}{M} + \frac{I}{M}(t_0 \sqrt{q} + \eta_2)\Big)
  \;=\; O\!\Big(N^{\delta - a} + \sqrt{\ln N}\, N^{(\lambda + 2\delta + 2a - \ell)/2} + N^{\delta + a - B}\Big),
\]
which is $o(1)$ under $a > \delta$, $\ell > \lambda + 2\delta + 2a$, and $B > \delta + a$.

For~(c), every failed middle gate depends only on $Z$, so its exact Boolean output multiplied by its top weight contributes purely to $b(y_Z)$.
Every succeeded middle gate $M_j$ was replaced by a unary function $u_j(y_i) = c_j + d_j y_i$ on some $i \in Q \cap U$; if $i$ was later marked into $Z$ by another failed gate, $u_j(y_i)$ goes into $b(y_Z)$, whereas if $i \in G$, multiplying by the top weight $a_j$ adds $a_j c_j$ to $b(y_Z)$ and $a_j d_j y_i$ to $L_{\mathrm{lin}}(y_G)$ (and raw/skip inputs in $G$ likewise enter $L_{\mathrm{lin}}(y_G)$, while top cutoff enters $b(y_Z)$).
Thus~\eqref{eq:surrogate} holds identically.
Whenever $F(y) = 0$, every replaced middle gate agrees exactly with its unary surrogate, so the top gate's score and Boolean output agree identically (even at ties, with no margin assumption; \id{flag\_domination}).
Each of the at most $2W$ flags is an off-window deviation of radius $> t_0 v_{j,-i}$, hence has uniform expectation at most $e^{-t_0^2/2}$.
\end{proof}

\subsection{Opposite-Strings Forcing and Proof of Theorem~\ref{thm:doorb}(b)}
\label{sec:opposite}

Hold the successful draw $(Q, x_2)$ and partition $Q = G \sqcup Z$ from Lemma~\ref{lem:pivot-linearize} fixed.
Let $Y \in \{-1,+1\}^L$ be drawn from a third independent ROBP single-LTF PRG of accuracy $\eta_3 = N^{-B}$ (with $B > 1 + \delta + 2$) on \emph{all} of $[L]$, and let $R \sim \{-1,+1\}^G$ be an independent truly uniform sign vector on $G$.
Write $Y = (Y_G, Y_Z)$ and $-Y = (-Y_G, -Y_Z)$.
Notice that both $Y$ and $-Y$ produce valid YES tables on $\mathcal{F}_{\mathrm{fin}}$ (using identical pass-$1$ and pass-$2$ exteriors, flipping only the third source; Proposition~\ref{prop:compilers}), and the partition $G \sqcup Z$ never enters their descriptions.

\begin{lemma}[Opposite-strings forcing; \id{Flags.choose\_pair}, \id{Surrogate.forced\_face}, \id{opposite\_forcing}]
\label{lem:opposite}
Suppose every output of the third source (both $Y$ and $-Y$) produces a YES instance of $\Pi$, while at most $2^b$ tables in $\mathrm{Table}(m)$ fail $\Pi_{\mathrm{NO}}$, where $b + 3 \le |G|$.
Assume $20 W (e^{-t_0^2/2} + \eta_3) < 1$.
Then $C_{j^*}$ does not solve $\Pi$.
\end{lemma}

\begin{proof}
Consider the four expectations $\E[F(Y)]$, $\E[F(-Y)]$, $\E_{Y,R}[F(R, Y_Z)]$, and $\E_{Y,R}[F(R, -Y_Z)]$.
Since each flag $F_t$ is a single LTF on $[L]$ and negating all signs preserves LTFs, both $\E[F(Y)]$ and $\E[F(-Y)]$ are at most $2W(e^{-t_0^2/2} + \eta_3)$.
For the two hybrid laws $(R, \pm Y_Z)$, \emph{fix $R \in \{-1,+1\}^G$ first}: for every fixed $R$, $z \mapsto F_t(R, \pm z)$ is a single LTF on $Z$ (extended by zero coefficients on $G$ to an LTF on $[L]$), so the ROBP source $Y$ fools it within $\eta_3$ against a fair $Z' \sim \{-1,+1\}^Z$ (\id{Flags.hybrid\_mean}).
Averaging over the independent fair $R$ gives
\[
  \E_{Y, R}[F(R, \pm Y_Z)] \;\le\; \E_{R, Z'}[F(R, \pm Z')] + 2W\eta_3 \;\le\; 2W\big(e^{-t_0^2/2} + \eta_3\big)
\]
(crucially, we never condition $Y_G$ on $Y_Z$).
Writing $h_\pm(y) = \E_R[F(R, \pm y_Z)]$, the combined nonnegative random variable
\[
  \Psi(Y) \;=\; F(Y) + F(-Y) + 4 h_+(Y) + 4 h_-(Y)
\]
satisfies $\E[\Psi(Y)] \le 10 \cdot 2W (e^{-t_0^2/2} + \eta_3) < 1$.
Hence there exists a deterministic seed realizing a word $y \in \{-1,+1\}^L$ with $\Psi(y) < 1$.
Since $F(y), F(-y) \in \N$, we obtain simultaneously
\[
  F(y) = 0, \qquad F(-y) = 0, \qquad h_+(y) < \frac{1}{4}, \qquad h_-(y) < \frac{1}{4}.
\]
Suppose for contradiction that $C_{j^*}$ solves $\Pi$.
Because both $y$ and $-y$ yield YES tables and $F(y) = F(-y) = 0$, the surrogate $\widetilde{C}$ accepts both $y$ and $-y$.
Setting $u = L_{\mathrm{lin}}(y_G)$ and using oddness $L_{\mathrm{lin}}(-y_G) = -u$,~\eqref{eq:surrogate} gives
\[
  u + b(y_Z) \;\ge\; 0 \qquad \text{and} \qquad -u + b(-y_Z) \;\ge\; 0.
\]
Choose $z \in \{y, -y\}$ with $L_{\mathrm{lin}}(z_G) \le 0$ (pick $z = y$ if $u \le 0$, else $z = -y$).
Then $b(z_Z) \ge -L_{\mathrm{lin}}(z_G) \ge 0$ (\id{Surrogate.forced\_face}).
Now fix the bad coordinates to $z_Z$ and vary $R \sim \{-1,+1\}^G$ uniformly on the $|G|$-dimensional subcube $\mathcal{F}_z$.
Pairing each $R$ with $-R$, oddness $L_{\mathrm{lin}}(-R) = -L_{\mathrm{lin}}(R)$ guarantees that at least one of $L_{\mathrm{lin}}(R), L_{\mathrm{lin}}(-R)$ is nonnegative (both if zero), so $\widetilde{C}(R, z_Z) = 1$ on at least half of $\mathcal{F}_z$ (\id{Surrogate.half\_face}).
Because $\E_R[F(R, z_Z)] < 1/4$ and $|\widetilde{C} - C_{j^*}| \le F$, the real circuit $C_{j^*}$ accepts strictly more than $1/2 - 1/4 = 1/4$ of $\mathcal{F}_z$.
Yet $C_{j^*}$ must reject every NO table, so its acceptance fraction on $\mathcal{F}_z$ is at most $2^{b - |G|} \le 1/8 < 1/4$, a contradiction.
\end{proof}

\begin{lemma}[Exact open region for Candidate~T; \id{UnrestrictedRegions.single\_region}]
\label{lem:T-region}
For rationals $\delta \ge 0$ and $\gamma > 0$, there exist rationals $a > 0$ and $\gamma < \lambda < \ell < 1$ satisfying
\begin{equation}
\label{eq:T-system}
  3\ell + 2\delta \;<\; 1, \qquad a \;>\; \delta, \qquad \ell \;>\; \lambda + 2\delta + 2a
\end{equation}
if and only if $14\delta + 3\gamma < 1$.
\end{lemma}

\begin{proof}
From~\eqref{eq:T-system}, $a > \delta$ implies $\ell > \lambda + 4\delta$, so $3\lambda + 12\delta < 3\ell < 1 - 2\delta$, giving $14\delta + 3\gamma < 14\delta + 3\lambda < 1$.
Conversely, if $14\delta + 3\gamma < 1$, pick $\lambda > \gamma$ with $14\delta + 3\lambda < 1$, choose $\ell \in (\lambda + 4\delta,\, (1 - 2\delta)/3)$, and pick $a > \delta$ close enough to $\delta$ that $\lambda + 2\delta + 2a < \ell$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:doorb}(b) and Corollary~\ref{cor:doorb-witnesses}(a)]
Given $14\delta + 3\gamma < 1$, choose $(a, \ell, \lambda)$ via Lemma~\ref{lem:T-region}, pick $C$ with $C^2/2 > 1 + \delta + 2$ and $B > 1 + \delta + 2$, and apply Lemmas~\ref{lem:first-pass} and~\ref{lem:pivot-linearize} to obtain the subcube $\mathcal{F}_{\mathrm{fin}}$ and partition $G \sqcup Z$ with $|G| = (1 - o(1)) 2^{\lfloor \lambda m \rfloor} \ge \frac{1}{4} N^\lambda$.
With the stream implementation for the chosen measure, Proposition~\ref{prop:compilers} puts both opposite fillings $Y$ and $-Y$ in its YES set, including the fixed exteriors. By Lemma~\ref{lem:counting}, the exception count through $s_2(m) = \lceil N^\gamma \rceil$ satisfies $b + 3 \le |G|$ eventually because $\gamma < \lambda$.
Since $20 W (e^{-t_0^2/2} + N^{-B}) = o(1)$, Lemma~\ref{lem:opposite} yields a contradiction (mechanized conditionally by \id{unrestricted\_thr3\_polylog}, \id{single\_transfer\_strict}, and \id{unrestricted\_thr3\_1049}).
Table~\ref{tab:doorb-witnesses} summarizes all three concrete Door~B witnesses, and Table~\ref{tab:doorb-measures} summarizes the four meta-complexity measure specializations of Theorem~\ref{thm:doorb}.
\end{proof}

\begin{table}[t]
\centering
\caption{Unified specialization of Theorem~\ref{thm:doorb} across all four meta-complexity measures (regions $14\delta + 3\gamma < 1$ for single $\THR^3$ and $14\delta + 15\gamma < 1$ for $\Vote_\kappa \circ \THR^3$ and $\MAJ^4$, against high cutoff $\lceil N^\gamma \rceil$ with standard or strict rejection).}
\label{tab:doorb-measures}
\footnotesize
\begin{tabularx}{\textwidth}{@{} >{\raggedright\arraybackslash}p{0.15\textwidth} c >{\raggedright\arraybackslash}p{0.34\textwidth} >{\raggedright\arraybackslash}X @{}}
\toprule
Problem & Low $s_1(m)$ & Assembled YES table bound (Prop.~\ref{prop:compilers}) & Conditional Lean~4 export (\id{DoorBMain.lean}) \\
\midrule
$\GapMCSP$ & $m^5$ & $C_B m^4$ binary circuit gates & \id{unrestricted\_gapMCSP} \\
$\GapMKtP$ & $m^4$ & $|p|+\lceil\log_2 T\rceil\le C_B m^3\log m$ on the efficient printer & \id{unrestricted\_gapMKtP} \\
$\GapMKTP$ & $m^{12}$ & $|p|+T\le C_B m^{10}$ with at most quadratic simulation overhead & \id{unrestricted\_gapMKTP} \\
$\GapMFSP$ & $m^{20}$ & $C_B m^{13} \log m$ De Morgan formula leaves & \id{unrestricted\_gapMFSP} \\
\bottomrule
\end{tabularx}
\end{table}

\begin{remark}[Why opposite-strings forcing does not extend to a vote]
\label{rem:opp-vote}
Suppose $Z$ is nonempty and $|G|\ge 2$. Fix a sign vector $z$ and take the OR of two threshold tests, one for $x=z$ and one for $x=-z$. Each test is a conjunction of literals and the OR is an integer vote of mass two.
This vote accepts both opposite words, yet on the face $x_Z=z_Z$ it accepts just the single completion $x_G=z_G$, a fraction $2^{-|G|}$ of that face.
The forcing step in Lemma~\ref{lem:opposite} relies essentially on having a \emph{single} real linear combination $L_{\mathrm{lin}}(y_G) + b(y_Z) \ge 0$ whose homogeneous slope is fixed across both signs.
\end{remark}

\begin{table}[t]
\centering
\caption{Interior parameter witnesses for Corollary~\ref{cor:doorb-witnesses} (\id{Unrestricted\allowbreak Regions.lean}, \id{DoorBMain.lean}). In row~T, the mark and pass-2 failure exponents are relative to the final dimension $qM = 2^{\lfloor \lambda m \rfloor}$.}
\label{tab:doorb-witnesses}
\footnotesize
\setlength{\tabcolsep}{4pt}
\begin{tabularx}{\textwidth}{@{}l r r l r >{\raggedright\arraybackslash}X@{}}
\toprule
Route & $1+\delta$ & $\gamma$ & Witness $(\ell, a, \lambda)$ & LHS & Exponents (pass-1 mult., marks, pass-2) \\
\midrule
T (\id{single\_1049}) & $1.049$ & $0.100$ & $(0.299, 0.0495, 0.101)$ & $0.986$ & $-0.0025,\; -0.0005,\; -0.0005$ \\
V (\id{vote\_1070}) & $1.070$ & $0.001$ & $(0.286, 0.0712, 0.0011)$ & $0.995$ & $-0.0010,\; -0.0001,\; -0.00015$ \\
V (\id{vote\_1034}) & $1.034$ & $0.034$ & $(0.310, 0.0684, 0.0342)$ & $0.986$ & $-0.0010,\; -0.0002,\; -0.0013$ \\
\bottomrule
\end{tabularx}
\end{table}

\section{Bounded Sharing, Locality and Magnification}
\label{sec:extensions}

\subsection{Two-Layer Vote and Bounded-Sharing Polylogarithmic Regimes}
\label{sec:restricted-regimes}

\begin{proof}[Proof of Theorem~\ref{thm:restricted}]
For part~(a) ($\Vote_\kappa \circ \THR^2$, \id{vote\_two\_layers}, \id{vote\_two\_polylog}), apply the preliminary restriction of Section~\ref{sec:prelim-base} directly at density $p = N^{-u}$ ($2\delta < u < 1$).
Because only one real layer remains after folding, every child of the vote is already a single LTF on $(1 - o(1)) N^{1-u}$ bits, fooled directly by a single ROBP PRG without any overwrite generator.
The condition $\max(0, 1 + \delta - 3u/2) < \beta < \gamma < 1 - u$ is feasible for $u \in (\frac{2}{3}(1 + \delta - \beta),\, 1 - \beta)$, which is nonempty iff $2\delta + \beta < 1$ (\id{Schedule.vote\_two\_region}).
When $\delta < 1/2$, choosing $u \in (\frac{2}{3}(1 + \delta),\, 1)$ makes the expected number of exact active multiples $O(W p^{3/2}) = o(1)$, eliminating the exception list completely and yielding a polylogarithmic low cutoff $m^k$ (for $k \ge k_0$) against high cutoff $N^\gamma$ ($0 < \gamma < 1 - u$).

For parts~(b)--(c) ($\Vote_\kappa \circ \THR^3$ with restricted first layer, \id{fanout\_polylog}, \id{fanin\_polylog}), suppose the padded first layer obeys the moment bound $\sum_i D_i \sqrt{f_i} \le O(W N^\chi)$.
Run two independent affine-prefix masks of densities $p = N^{-u}$ and $q = N^{-v}$ with ROBP exteriors, requiring \emph{zero} exact active multiples at both layers (no marks and no approximate flags):
\begin{enumerate}
  \item At pass~1, the expected active multiples are $O(W p^{3/2}) = o(1)$ once $u > 2(1+\delta)/3$, and the expected outgoing singleton mass entering layer~2 is $O(p \sum_i D_i \sqrt{f_i}) = O(N^{1 + \delta + \chi - u})$.
  \item At pass~2, expected active multiples are $O(N^{1 + \delta + \chi - u} q^{3/2}) = o(1)$ once $3v/2 > 1 + \delta + \chi - u$, leaving positive final dimension exponent $1 - u - v > 0$ provided $v < 1 - u$.
\end{enumerate}
Eliminating $v$ gives $u < 1 - 2\delta - 2\chi$; pairing with $u > 2(1+\delta)/3$ yields $8\delta + 6\chi < 1$.
If bottom fan-out satisfies $D_i \le B N^\alpha$, Cauchy--Schwarz gives $\sum_i D_i \sqrt{f_i} \le (\sum_i D_i \cdot \sum_i D_i f_i)^{1/2} = O(W N^{\alpha/2})$, i.e., $\chi = \alpha/2$, yielding $8\delta + 3\alpha < 1$ (\id{Schedule.fanout\_region}; e.g., at $\alpha = 0$, $\delta = 0.12$, $u = 0.75$, $v = 0.248$ leaves dimension exponent $0.002$).
If instead bottom fan-in satisfies $f_i \le B N^\alpha$, then $\chi = \alpha/2$ and the exact pair bound~\eqref{eq:act-moments} sharpens the pass-$1$ multiple mean to $O(W p^2 N^{\alpha/2}) = o(1)$ once $u > (1 + \delta + \alpha/2)/2$, which paired with $u < 1 - 2\delta - \alpha$ yields $10\delta + 5\alpha < 2$ (\id{Schedule.fanin\_region}).
(We note a minor modeling nuance from \id{P2L1}~\S3.1: Lean's \id{Scope.fanin} caps \emph{physical} first-layer pins $\wires(g) \le B N^\alpha$, whereas~\eqref{eq:act-moments} uses merged nonzero support $f_g \le \wires(g)$; preprocessing away zero weights and repeated pins on the same variable makes the two coincide without increasing wires.)
\end{proof}

\begin{remark}[Why unit weights alone do not satisfy the $\chi$ moment]
\label{rem:stress-chi}
Reserve half the inputs for disjoint odd majorities of width $f \asymp N^{1/2}$ and feed each into $D \asymp N^{1/2 + \delta}$ distinct second-layer majority gates (each paired with a fresh literal).
For $0 \le \delta < 1/8$, this fits $O(N^{1+\delta})$ total wires with simple unweighted majorities, yet $\sum_i D_i \sqrt{f_i} = \Theta(N^{1 + \delta + 1/4})$, violating $8\delta + 6\chi < 1$ even at $\delta = 0$.
This demonstrates precisely why Section~\ref{sec:doorb-vote}'s price-split marking was needed to handle unrestricted sharing.
\end{remark}

\subsection{Partial Tables, Weight-Capped Tables, and Weak vs.\ Polynomial Sparsity}
\label{sec:variants}

\paragraph{Partial $\MCSP$ (blank-half reduction).}
In partial $\MCSP$ (minimizing over total completions of a ternary table with $\star$-entries), fix the second half of the address space ($x_0 = 1$) to $\star$ and place an $(m-1)$-variable table of length $N' = N/2$ in the first half ($x_0 = 0$).
Any small circuit on $m-1$ bits extends to a valid completion by ignoring $x_0$, while restricting any completion circuit to $x_0 = 0$ recovers a circuit of at most the same size (up to a fixed constant if constants are charged).
To absorb the lost address bit and additive constant cleanly on the NO side, choose $\gamma' > \gamma$ still strictly inside $14\delta + k\gamma' < 1$ ($k = 15$ for V, $k = 3$ for T; \id{blank\_half\_slack}); then $(N')^{\gamma'} > N^\gamma + O(1)$ eventually (\id{padded\_high}), transferring Theorem~\ref{thm:doorb} to partial tables with a compulsory blank half.
No claim is made for arbitrary distributions of blanks.

\paragraph{Weight-capped $\MCSP$ (zero padding).}
If input tables are restricted to Hamming weight at most $s$, every allowed table has a trivial DNF of $O(s m + m)$ binary gates, so if $O(s m) < s_2$ there are \emph{no forced NO inputs} at all.
For a polynomial weight cap $s = N^\rho$ ($0 < \rho \le 1$), embed a complete table of length $N' = 2^{\lfloor \rho m \rfloor}$ into the all-zero prefix subcube and pad all remaining coordinates with $0$.
Adding the prefix conjunction costs $O(m)$ gates, absorbed by doubling the low cutoff to $2 m^5$ (\id{padded\_low}).
In the smaller universe of size $N'$, the solver wire exponent transforms to $(1 + \delta)/\rho$ and the high exponent to $\gamma/\rho$ (with slight upward slack for flooring, \id{padding\_slack}, \id{padded\_high}), giving the sufficient condition
\begin{equation}
\label{eq:weight-pad}
  14(1 + \delta) + k\gamma \;<\; 15\rho \qquad (k = 3 \text{ for T},\; k = 15 \text{ for V}),
\end{equation}
which forces $\rho > 14/15 \approx 0.9333$ even as $\delta, \gamma \downarrow 0$ (\id{padded\_density}).

\paragraph{Weak sparsity versus polynomial sparsity.}
For all four measures $(K, m^r)$ in Theorem~\ref{thm:doorb}, Lemma~\ref{lem:counting} bounds the number of YES tables by $2^{O(m^{r+1})}$, which is at most $2^{\lfloor N^\beta \rfloor}$ eventually for \emph{every} fixed rational $\beta > 0$ (\id{weak\_sparsity}).
However, \emph{ordinary polynomial sparsity fails}: every table of Hamming weight $m^2$ has a De Morgan DNF of $O(m^3)$ leaves (and $O(m^3)$ gates), and there are $\binom{N}{m^2} \ge (N/m^2)^{m^2} = N^{\omega(1)}$ such tables.
(Likewise, on any $d$-dimensional subcube with $d = o(N/m^k)$, every completion lies within Hamming distance $d/N = o(m^{-k})$ of a single simple completion, so Theorem~\ref{thm:doorb} gives no average-case approximation gap of error $m^{-k}$.)

\subsection{Locality, Oracle Extensions, and Structural Obstructions}
\label{sec:obstructions}

Why did we build two-pass fair restrictions instead of transplanting the coupled-lattice and nested-cut dictionary of \citet{HK26Paper1} to $\MCSP$, and how does our lower bound interact with the locality barrier of \citet{CHOPRS20}?
Three sharp propositions answer both questions.

\begin{proposition}[Lattice/dictionary obstructions and active-price separation]
\label{prop:obstructions}
\begin{enumerate}
  \item[(a)] \emph{(Exact two-trade criterion for nested cuts.)} A fixed Boolean gate $g : \{0,1\}^k \to \{0,1\}$ satisfies the equal-tally uniqueness lemma of \citet{HK26Paper1} across all finite domains and difference-preserving maps iff its sections on every varying subset are totally ordered by inclusion; equivalently, there exist no $u, v, w, z \in \{0,1\}^k$ with $u + v = w + z$ in $\Z^k$, $g(u) = g(v) = 1$, and $g(w) = g(z) = 0$.
  Parity ($\mathrm{XOR}$) fails already at $k = 2$, and the monotone gate $(x \land z) \lor (y \land w)$ fails at $k = 4$.
  Moreover, under an oriented lattice sweep, a parity gate with one dedicated coin per rank stays active at \emph{every} shift; under independent masks of density $p$, parity of arity $f = 1/p$ survives with probability $1 - (1-p)^f \to 1 - e^{-1} \approx 0.632$.
  \item[(b)] \emph{(Active-price separation on faces containing simple tables.)} Fix $0 < \delta < 1/14$, $0 < \lambda < 1 - 3\delta/2$, $R = \lfloor N^\lambda \rfloor$, and \emph{any} set $S_N \subseteq \{0,1\}^N$ with $\log_2(|S_N| + 1) = N^{o(1)}$ (including the union of all our polylog YES sets).
  There exists a bank of real threshold gates of total physical price $O(N^{1+\delta})$ such that: (i)~some $R$-face has active price $O(R N^{3\delta/2})$ (achieved by the coupled lattice of \citealp{HK26Paper1}), yet (ii)~\emph{every} $R$-face containing even a single point $x \in S_N$ has active price $\Omega(R N^{7\delta/4})$.
  \item[(c)] \emph{(Tightness of first-pass exact multiple elimination.)} For any $p \asymp N^{-u}$ ($0 < u < 1$) and any prescribed menu of $\exp(N^{o(1)})$ restrictions each keeping $\Theta(pN)$ live bits, if $1 + \delta - 3u/2 > 0$ then a random bank of $\Theta(W/f)$ odd signed majorities of width $f \asymp 1/p$ leaves $\Omega(W p^{3/2})$ active multi-input gates on \emph{every} restriction in the menu simultaneously.
\end{enumerate}
\end{proposition}

\begin{proof}[Proof sketch]
For~(a), varying coordinates are identical across difference-preserving maps while fixed coordinates define two sections; nested acceptance sets force equal tallies to coincide, whereas incomparable sections yield two inputs forming an integer checkerboard $u + v = w + z$, and conversely decomposing coordinates where $u \ne v$ by agreement with $w$ vs.\ $z$ recovers two incomparable sections.
For~(b), claim~(i) follows directly from the coupled lattice of \citet{HK26Paper1} with $H = \lfloor N/(8R) \rfloor$ and $L_0 = \lfloor c H N^{-\delta/2} \rfloor$.
For~(ii), take $\lfloor N^{1+\delta}/f \rfloor$ independent odd signed majorities of width $f \asymp N^{3\delta/2}$ (each given $f$ distinct second-layer consumers, total price $O(N^{1+\delta})$).
For any fixed $x \in S_N$ and $R$-subset $J$, the probability of exactly one hit in $J$ is $(1-o(1)) f R / N$, and given that hit the other $f-1$ signs tie at $x$ with probability $\Theta(f^{-1/2})$, giving mean active hits $\Omega(R N^{\delta/4}) \gg \log(|S_N| \binom{N}{R})$.
Chernoff plus a union bound over all $(x, J)$ multiplies the surviving count by price $2f$ to yield $\Omega(R N^{7\delta/4})$.
For~(c), with $f \asymp 1/p$, hypergeometric expansion gives $\Omega(1)$ probability of exactly two hits in $R = \Theta(pN)$ live bits and $\Theta(f^{-1/2})$ probability that the remaining odd signed sum equals $\pm 1$, giving mean $\Omega(W p^{3/2})$ active multiples; Chernoff plus a union bound over $\exp(N^{o(1)})$ restrictions completes the proof.
\end{proof}

Even though Paper~1's lattice/dictionary proof does not relativize gate-for-gate, our \emph{Candidate~V} lower bound does extend to small local oracles in two explicit architectures (in the sense of \citealp[Definition~62 and Proposition~63]{CHOPRS20}):

\begin{proposition}[Positive local-oracle extensions of Candidate~V]
\label{prop:local-oracles}
In the setting of Theorem~\ref{thm:doorb}(a) (all four measures, $\Vote_\kappa$ output):
\begin{enumerate}
  \item[(a)] \emph{(Local oracles inside the three paid layers.)} If arbitrary gates in any of the three paid layers are replaced by arbitrary Boolean oracle gates of fan-in at most $O(N^c)$ ($c \ge 0$), the lower bound holds whenever $14\delta + 15(\gamma + c) < 1$.
  \item[(b)] \emph{(Parallel oracle check layer over a shared hash pool.)} If an unrestricted $\THR^3$ network of $O(N^{1+\delta})$ wires is followed by polynomially many parallel arbitrary oracle gates, each reading any subset of a \emph{common pool} of $O(N^h)$ third-layer outputs together with at most $O(N^c)$ direct raw input bits, followed by $\Vote_\kappa$, the lower bound holds whenever $14\delta + 15(\gamma + \max(2h, c)) < 1$.
\end{enumerate}
\end{proposition}

\begin{proof}[Proof sketch]
For~(a), run Candidate~V's two passes with $\lambda > \gamma + c$.
At pass~1, a bottom oracle of fan-in $f \le O(N^c)$ hits $\ge 2$ live inputs with probability at most $\binom{f}{2} p^2$, summing to $O(W N^c p^2) = o(1)$, while surviving literal oracles pay all outgoing uses ($O(W p N^c)$, absorbed since $a > \delta + \lambda > c$).
At pass~2 on $E$, middle oracles hit $\ge 2$ unmarked inputs with expected total $O(I N^c q^2) = O(I q^{3/2})$ since $\ell - \lambda > 2c$.
Finally, thin the $\Theta(N^\lambda)$ surviving bits once more at density $N^{-w}$ ($c < w < \lambda - \gamma$) via a $k$-wise independent mask ($k(w-c)$ exceeding the polynomial oracle count exponent) and zero the exterior: every surviving top oracle reads $< k$ bits (a sum of $\le 2^k$ conjunctions, each an LTF), so restricting the single-LTF ROBP source to the mask fools every oracle to error $2^k \eta$.

For~(b), take $\lambda > \gamma + \max(2h, c)$ and $\max(2h, c) < w < \lambda - \gamma$.
After passes~1 and~2, each of the $O(N^h)$ hash bits is a single LTF on $\Theta(N^\lambda)$ bits.
Color the $\Theta(N^\lambda)$ positions using $B' \asymp N^w$ colors via a $k$-wise independent hash (generating each of the $O(m)$ color bits for formulas via an independent constant-$t = k$ copy of the $\F_Q$ table construction of Proposition~\ref{prop:compilers}(d), costing $O_k(m^6 \log m)$ leaves and preserving the $m^{20}$ cutoff!) and pick one color uniformly.
Every direct raw query sees $< k$ surviving bits simultaneously.
For each hash LTF, sorting the $B'$ disjoint color blocks by decreasing $\ell_2$-norm, Paley--Zygmund ($\Prb[|X| \ge v/2] \ge 3/16$ for block sums of fourth moment $\le 3 s^4$) plus Sperner's antichain bound (or Lemma~\ref{lem:window-conc}(b) directly) bounds the probability of landing inside radius $t_0 v$ of the cutoff by $O(t_0 / \sqrt{B'})$, summing across all $O(N^h)$ hash bits to $O(N^h t_0 N^{-w/2} + N^h \eta) = o(1)$.
Freezing all $O(N^h)$ hash bits to their off-window constants with single-LTF error flags incurs total mistake probability $O(N^h(e^{-t_0^2/2} + \eta)) = o(1/(S+1))$ under both fair and generated fillings; once the hash bits are fixed, the direct raw checks reduce to $< k$-juntas as in~(a).
\end{proof}

\paragraph{Where an oracle actually wins.}
In contrast to Proposition~\ref{prop:local-oracles}, increasing depth or adaptivity produces unconditional oracle upper bounds for exact polylog $\MCSP$ (and any sparse YES set $S_N$ with $t = \max(m, \lceil \log_2(|S_N| + 1) \rceil) = m^{O(1)}$):
\begin{enumerate}
  \item Using the almost-good linear code of \citet[Theorem~2.6]{CJW19} at depth $r + 2$ ($r \ge 2$) and wire count $N^{1 + c_0 \varphi^{-r} + o(1)}$ ($\varphi = (1+\sqrt{5})/2 \approx 1.618$, $c_0 > 1$), a random projection onto $O(t)$ code bits is injective on $S_N$ by constant relative distance.
  Computing this hash once and running $O(N/t)$ parallel block-check oracles of arity $O(t)$ (asking whether a word in $S_N$ matches the hash and block $i$) followed by an $\mathrm{AND}$ solves exact membership in depth $r + 4$ (paid depth $r + 3$ before $\mathrm{AND}$) with $O(N)$ oracle pins---beating \emph{every} fixed wire excess $\delta > 0$ at sufficiently large constant depth.
  \item Allowing $j$ adaptive layers of $N^c$-fan-in parity oracles with $j c > 1$ computes a $(2t+1)$-bit injective linear hash in $O_j(N t) = N^{1+o(1)}$ wires, followed by block checks and $\mathrm{AND}$ (at $c > 1/2$, two parity rounds plus checks and $\mathrm{AND}$ give a four-layer $N^{1+o(1)}$-wire solver, violating $14\delta + 15(\gamma + c) < 1$).
\end{enumerate}

\subsection{Why the Wire Bounds Do Not Imply a Superpolynomial Separation}
\label{sec:magnification}

A central reason to prove polylogarithmic-cutoff lower bounds for $\MCSP$, $\MKtP$, $\MKTP$, and $\MFSP$ is to test how close constant-depth threshold wire bounds come to hardness magnification.
Table~\ref{tab:magnification} audits our bounds against the four primary magnification frameworks and a clocked $\classE$ kernel:
\begin{itemize}
  \item \textbf{\citet[Theorems~1.1 and~1.4]{OPS21}:} Theorem~\ref{thm:doorb}(a) matches their exact cutoff quantifiers: for fixed $\delta < 1/14$ and sufficiently small $\gamma > 0$, every sufficiently small $\beta < \gamma$ places both $\GapMCSP[N^\beta/(cm), N^\beta]$ and $\GapMKtP[N^\beta, N^\beta + cm]$ strictly inside our gap eventually (including strict rejection above the high cutoff).
  However, their $\classNP \not\subseteq \Ppoly$ and $\classEXP \not\subseteq \Ppoly$ implications require \emph{unbounded-depth} general binary circuits; Theorem~1.1(3) requires $\mathrm{AND} \circ \THR \circ \THR \circ \mathrm{XOR}$ \emph{gates}; and Theorem~1.1(4) requires majority wires $N^{1 + 2/r + \varepsilon}$ at depth $2r + D + 1$.
  Even donating the final $\mathrm{AND}$, fitting $2/r < 1/14$ requires $r \ge 29$ and total depth at least $D + 59$.
  \item \textbf{\citet[Theorems~1.1(7), 1.6(7), 2.6, 3.4]{CJW19}:} Exact polylog $\MCSP$ lies in $\classNP$ and satisfies $2^{N^\beta}$-sparsity for every fixed $\beta > 0$ (\id{weak\_sparsity}).
  Yet to magnify a lower bound against $\TC_D[N^k]$ using a code of parameter $r \ge 2$, the simulation pays depth $D + r + 3$ (paid real depth $D + r + 2$ even with a free final $\mathrm{AND}$) and wire excess $\max((k-1)\beta,\, c_0 \varphi^{-r})$.
  Even relaxing $c_0$ to $1$, $\varphi^{-5} \approx 0.09017 > 1/14$ forces $r \ge 6$ and paid depth at least $D + 8 \ge 9$, far above depth three.
  \item \textbf{\citet[Theorems~1.4 and~1.7]{MMW19}:} For exact decision $\MKTP[N^{\varepsilon/b}]$ (targeting $\classNP \not\subseteq \TC$) and $\MKtP[N^{\varepsilon/b}]$ (targeting $\classEXP \not\subseteq \TC$), Theorem~\ref{thm:doorb} literally meets the cutoff family for any $\varepsilon < 1/29 \approx 0.0345$ in Candidate~V (setting $\delta = \varepsilon$ and $\gamma$ just above $\varepsilon$) or $\varepsilon < 1/17 \approx 0.0588$ in Candidate~T, since $m^{12} < N^{\varepsilon/b} < N^\gamma$ eventually for every fixed $b \ge 1$.
  However, MMW's proof sets $L = N^{2\varepsilon/b}$ and requires depth $O(b/\varepsilon)$ (where $b$ depends on the hypothetical polynomial solver) and states its hypothesis in circuit \emph{size} (gates), not physical wires.
  \item \textbf{\citet[Theorem~1]{CHOPRS20} and clocked $\classE$ kernel:} CHOPRS's worst-case/approximate equivalences require general circuits and either near-linear high cutoff $N/m^c$ or approximation error $m^{-c}$, neither of which holds on an $N^\lambda$-dimensional subcube.
  Using a single clocked $\classE$ kernel (padded to enumerate all $m^C$-size descriptions and run a universal simulation of the CJW encoder), separating $\classE \not\subseteq \TC$ would suffice if one proved a polylog-cutoff lower bound at unbounded paid depths $d$ with wire excess $\lambda_d$ satisfying $\limsup_{d \to \infty} \lambda_d \varphi^d = \infty$.
  Here both $1/H_d$ (base $\approx 2.75$) and $1/J_d$ (base $> 2$) decay strictly faster than $\varphi^{-d}$ ($\varphi \approx 1.618$), and our polylog bounds sit at depth three.
  \item \textbf{Other magnification, bootstrapping, and natural-proof baselines.}
  The probabilistic-formula magnification of \citet{CJW20}, the $2N + O(N/\log\log N)$ probabilistic general-circuit magnification of \citet{CLY22} (at $m \le s \le m^2/\log m$), and the $\classP$-uniform approximation magnification of \citet{AM25} all require distinct outer circuit models or smaller cutoffs.
  Similarly, downward self-reducibility amplification~\citep{AK10} and quantified-derandomization bootstrapping~\citep{CT19} require wire excesses beating $c^{-d}$ across infinitely many depths (with $c < \varphi$ and $2^{N^{o(1)}}$ deterministic runtime for \citealp{CT19}; see also the black-box bootstrapping barrier of \citealp{FLY22} and the natural-proofs framework of \citealp{RR97}).
\end{itemize}
Consequently, \emph{no superpolynomial separation or unrestricted-depth magnification consequence is claimed or implied}.

\begin{table}[t]
\centering
\caption{Audit of Theorem~\ref{thm:doorb} against published hardness-magnification premises. Although our polylogarithmic-to-power gaps match the cutoff and weak-sparsity quantifiers of several theorems, the depth, wire-decay, and gate-vs.-wire requirements remain unpaid.}
\label{tab:magnification}
\footnotesize
\begin{tabularx}{\textwidth}{@{} >{\raggedright\arraybackslash}p{0.20\textwidth} >{\raggedright\arraybackslash}p{0.27\textwidth} >{\raggedright\arraybackslash}p{0.24\textwidth} >{\raggedright\arraybackslash}X @{}}
\toprule
Framework & Target separation & Matched by Theorem~\ref{thm:doorb} & Unpaid gap blocking separation \\
\midrule
\citet{OPS21} Thm.~1.1, 1.4 & $\classNP, \classEXP \not\subseteq \Ppoly$ or $\MAJ_D[\mathrm{poly}]$ & Cutoffs $[N^\beta/(cm), N^\beta]$ and $[N^\beta, N^\beta+cm]$, strict rejection & Unbounded binary depth; or $\MAJ$ depth $2r+D+1 \ge D+59$ for $2/r < 1/14$ \\
\citet{CJW19} Thm.~1.1(7), 1.6(7) & $\classNP \not\subseteq \TC_D[N^k]$ (and $\classEXP$ search) & Exact $\classNP$ polylog $\MCSP$, $2^{N^\beta}$-sparsity (\id{weak\_sparsity}) & Paid real depth $D + r + 2 \ge D + 8$ since $\varphi^{-5} \approx 0.0902 > 1/14$ \\
\citet{MMW19} Thm.~1.4, 1.7 & $\classNP, \classEXP \not\subseteq \TC$ & Exact cutoffs $N^{\varepsilon/b}$ ($\forall b \ge 1$) for $\varepsilon < 1/29$ (V) or $< 1/17$ (T) & Depth $O(b/\varepsilon)$ growing with solver degree; size (gates) vs.\ physical wires \\
\citet{CHOPRS20} Thm.~1; clocked $\classE$ & Natural proofs; $\classE \not\subseteq \TC$ & Polylog YES cutoff; local-oracle bounds at depth~3 & General circuits / high $N/m^c$ / $m^{-c}$ approx.; need $\limsup_d \lambda_d \varphi^d = \infty$ \\
\bottomrule
\end{tabularx}
\end{table}

\section{Machine Verification in Lean 4}
\label{sec:lean}

The Lean~4 library \id{MCSP\allowbreak Threshold\allowbreak LowerBounds} checks finite counting and probability arguments, the vote and opposite-string contradictions, parameter schedules and conditional asymptotic transfers.
For Theorem~\ref{thm:doorb}, fix a measure and the wire and vote parameters. The \id{supply} fields of \id{DoorB.SingleImplementation} and \id{DoorB.VoteImplementation} require experiments for each rational $a>0$ and $0<\lambda<\ell<1$. Their constants and threshold length must work for all eligible circuits (Section~\ref{sec:scope}).
The hypotheses require the relevant fold for each successful draw on the actual composed subcube. The single-output fold must also use the bad coordinates from that draw.
For a printer or bit machine the cost evidence concerns the complete table on that machine. The general Lean counting lemmas alone give no such simulation guarantee.
The other lower bounds use \id{FullConstruction}, \id{PreliminaryConstruction}, \id{RefinedConstruction}, \id{OnePassConstruction} or \id{TwoPassConstruction}.
Table~\ref{tab:lean-assurance} distinguishes these inputs from the conclusions Lean derives.

\paragraph{Toolchain, inventory, and axiom audit.}
The library builds cleanly under Lean~4.36.0 (commit \id{611c117b\allowbreak faf7b7ae\allowbreak 1cfcf246\allowbreak ce6fba31\allowbreak e8f509e9}), Mathlib \id{v4.36.0} (commit \id{fc4f59e5\allowbreak 77feb1a4\allowbreak 956671bc\allowbreak 04ac18aa\allowbreak af8cd842}), and Lake~5.0.0-src; \id{lakefile.toml} sets \id{autoImplicit = false} and \id{warningAsError = true}, with manifest package name \id{mcsp-threshold-lean}.
It consists of 22 Lean modules (\id{MCSP\allowbreak Threshold\allowbreak LowerBounds.lean} plus 21 submodules) totaling 5{,}758 lines of Lean source and exactly 300 named theorems (296 public theorems plus 4 private helper theorems: \id{padded\_mean} in \id{ReadBound.lean} and \id{Activation.\allowbreak rank\_piece}, \id{many\_live}, \id{window\_sum} in \id{Activation.lean}).
The audited snapshot SHA-256 digest---computed by sorting the 25 source/build files (\id{MCSP\allowbreak Threshold\allowbreak LowerBounds.lean}, all 21 files under \id{MCSP\allowbreak Threshold\allowbreak LowerBounds/\allowbreak *.lean}, \id{lakefile.toml}, \id{lean-toolchain}, and \id{lake-manifest.json}) in the \id{C} locale and hashing their \id{shasum -a 256} listing---is
\[
  \texttt{4458ec10b33715d95f29389c38384ab7c41d2f918cff3b2dc7cf92b47a2c294e}.
\]
Complete source scans confirm zero occurrences of \id{sorry}, \id{admit}, custom \id{axiom}, \id{native\_decide}, \id{unsafe}, \id{implemented\_by}, \id{extern}, \id{partial}, \id{opaque}, \id{meta}, or custom macros/elaborators.
Running \id{\#print axioms} across all 296 public theorems (in \id{VerifyAxioms.lean}) and all 4 private helpers (audited via \id{import all}) confirms strictly standard Lean axioms only: 287 public (+ 4 private) theorems depend on \id{[propext, Classical.choice, Quot.sound]}, 6 public theorems depend on \id{[propext, Quot.sound]}, and 3 public theorems depend on \id{[Quot.sound]}.

\paragraph{Changes to the Lean hypotheses after review.}
An independent hostile kernel-and-semantic audit (\id{P2L1}) of our initial 272-theorem snapshot identified four interface gaps between the Lean record contracts and our prose constructions.
All four were resolved in the current 300-theorem verified snapshot (digest \id{4458ec10...}):
\begin{enumerate}
  \item \emph{Sparse-support PRGs and overflow envelopes (closing \id{P2L1}~\S1.1):} Added \id{SupportedOn}, \id{Sparse\allowbreak HalfspaceTest}, \id{Sparse\allowbreak LocalPRG}, \id{Sparse\allowbreak Expansion}, \id{Sparse\allowbreak Restricted\allowbreak Sandwich} (with constant $0/1$ overflow envelope \id{trivial} and \id{trivial\_gap}), \id{Sparse\allowbreak LeafBank}, \id{Sparse\allowbreak Writer}, \id{sparse\_terminal\_covered}, and \id{Reduction.\allowbreak fromSparseTrees} in \id{LocalPRG.lean}, \id{Overwrite.lean}, \id{Sandwich.lean}, and \id{Transfer.lean}, directly matching HHTT's support parameter $N'$ in~\eqref{eq:hhtt-sparse-cost}.
  \item \emph{Outer approximant-plus-flag error transfer (closing \id{P2L1}~\S1.2):} Added \id{approx\_flag\_transfer}, \id{Filling.\allowbreak approx}, and \id{Reduction.\allowbreak fromApprox} in \id{Transfer.lean}, transferring preliminary approximate replacement errors ($\varepsilon + 2\tau + r\varepsilon$) outside any overwrite hybrid.
  \item \emph{Exact composed faces and transported bad coordinates in Door~B (closing \id{P2L1}~\S1.3):} Added \id{Subcube.\allowbreak comp} and \id{Subcube.\allowbreak comp\_fill} in \id{Models.lean}, equipped \id{FirstStage}, \id{VoteStage}, and \id{PivotStage} with explicit coordinate embeddings (\id{liveEmbed}, \id{live\_range}) tying $M$ and $L$ to the actual live mask sets, defined the exact pass-$1$ face \id{FirstStage.\allowbreak face1} and composed final faces \id{VoteStage.\allowbreak finalFace} and \id{PivotStage.\allowbreak finalFace}, indexed \id{VoteFold} and \id{SingleFold} directly by those composed faces, and tied \id{SingleFold}'s bad partition to the exact transported set \id{PivotStage.\allowbreak badCoords} via \id{bad\_match} and \id{SingleFold.\allowbreak bad\_card\_eq}.
  \item \emph{Ceiling-safe and strict-rejection exports (closing \id{P2L1}~\S1.4):} Added \id{through\_floor} and \id{matched\_depth\_three\_ceil} ($\lfloor N/(2m)\rfloor + 1 \ge \lceil N/(2m)\rceil$) in \id{MainTheorem.lean}, and \id{Single\allowbreak Bound\allowbreak Strict}, \id{Vote\allowbreak Bound\allowbreak Strict}, \id{single\_transfer\_strict}, and \id{vote\_transfer\_strict} (rejecting $K > \lceil N^\gamma \rceil$) in \id{DoorBMain.lean}.
\end{enumerate}

\begin{table}[p]
\centering
\caption{Scope of the Lean~4 proofs. Each conditional exclusion requires the evidence in the third column. The fourth column lists the steps supplied in prose or by cited results.}
\label{tab:lean-assurance}
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\renewcommand{\arraystretch}{1.10}
\begin{tabularx}{\textwidth}{@{} >{\raggedright\arraybackslash}p{0.15\textwidth} >{\raggedright\arraybackslash}p{0.28\textwidth} >{\raggedright\arraybackslash}p{0.28\textwidth} >{\raggedright\arraybackslash}X @{}}
\toprule
Paper section & Proved unconditionally in Lean & Conditional theorem \& input & Proved in prose (external) \\
\midrule
Sec.~\ref{sec:models}: Models, counting, votes &
\id{Models}, \id{Counting}, \id{Density}, \id{VoteContradiction}, \id{DoorBMain}: \id{Subcube.\allowbreak comp\_fill}, \id{rooted\_circuit\_count}, \id{full\_circuit\_count}, \id{indexed\_count}, \id{formula\_count}, \id{Vote.\allowbreak contradiction}, \id{ceiling\_eval}, \id{predictor\_correlation} &
\id{Reduction.\allowbreak excludes}, \id{all\_outputs} (need one \id{Reduction}, short outputs, room, error) &
Sign/complement/tie normalization, skip padding (Rem.~\ref{rem:dag-norm}), universal machine semantics \\
Sec.~\ref{sec:tools}: Tools \& ROBP rounding &
\id{ReadBound}, \id{DisjointMarkov}, \id{Activation}, \id{RestrictionBounds}, \id{UnrestrictedRegions}: \id{product\_holder}, \id{disjoint\_markov}, \id{ranked\_activation}, \id{two\_stage\_tail}, \id{robp\_sandwich} &
\id{fromRoundedTests} (needs pointwise upper/lower ROBP tests and per-test PRG error) &
Fourier window integral (Lem.~\ref{lem:window-conc}), HHTT Lem.~6.19 / FK18 PRG, affine masks, compilers (Prop.~\ref{prop:compilers}) \\
Sec.~\ref{sec:full-table}: Full-table $H_d$ \& matched $1.11$ &
\id{LocalPRG}, \id{Overwrite}, \id{Sandwich}, \id{Schedules}: \id{Sparse\allowbreak LocalPRG}, \id{Sparse\allowbreak LeafBank}, \id{Sparse\allowbreak Writer.\allowbreak fools}, \id{sparse\_terminal\_covered}, \id{H\_values}, \id{full\_region}, \id{matched\_three} &
\id{full\_table}, \id{matched\_depth\_three}, \id{matched\_depth\_three\_ceil}, \id{gapMCSP}, \id{gapMKtP} (need \id{Full\allowbreak Construction} via \id{fromSparseTrees}) &
One-layer tree (Lem.~\ref{lem:one-layer}), HHTT Claim~4.8 / Cor.~6.20 / Thm.~6.21, seed-to-circuit/printer compilation, retuning \\
Sec.~\ref{sec:preliminary}: Prelim.\ $J_d$ \& refined $1.1235$ &
\id{Transfer}, \id{Schedules}: \id{approx\_flag\_transfer}, \id{Filling.\allowbreak approx}, \id{Reduction.\allowbreak fromApprox}, \id{J\_values}, \id{preliminary\_limit}, \id{original\_fixed\_limit}, \id{refined\_fixed\_limit} &
\id{preliminary}, \id{preliminary\_depth\_three} (\id{Preliminary\allowbreak Construction}); \id{refined\_depth\_three} (\id{Refined\allowbreak Construction}) &
Common simple exterior, exception list~\eqref{eq:exception-list}, singleton support erasure, outer flag transfer \\
Sec.~\ref{sec:doorb-vote}: Polylog V ($14\delta+15\gamma<1$) &
\id{UnrestrictedRegions}, \id{TwoPassMarking}: \id{vote\_region}, \id{vote\_1070}, \id{vote\_1034}, \id{Bottom.\allowbreak price\_split}, \id{first\_pass}, \id{Middle.\allowbreak marked\_comparison}, \id{second\_pass}, \id{face1}, \id{finalFace}, \id{finite\_vote\_exclusion} &
\id{vote\_transfer}, \id{vote\_transfer\_strict}, \id{unrestricted\_vote\_thr3\_polylog}, \id{unrestricted\_vote\_1070}, \id{unrestricted\_maj4\_1070}, \id{unrestricted\_gap*} (\id{Vote\allowbreak Implementation}) &
DAG-to-\id{FirstStage}/\id{VoteStage} compilation, affine masks, ROBP exteriors, pin injection, exact folds, short tables \\
Sec.~\ref{sec:doorb-single}: Polylog T ($14\delta+3\gamma<1$) &
\id{UnrestrictedRegions}, \id{OppositeStrings}: \id{single\_region}, \id{single\_1049}, \id{PivotStage.\allowbreak fail\_mean}, \id{expected\_bad}, \id{badCoords\_card}, \id{Surrogate.\allowbreak linearization}, \id{Flags.\allowbreak choose\_pair}, \id{opposite\_forcing}, \id{bad\_card\_eq}, \id{finite\_single\_exclusion} &
\id{single\_transfer}, \id{single\_transfer\_strict}, \id{unrestricted\_thr3\_polylog}, \id{unrestricted\_thr3\_1049}, \id{unrestricted\_gap*} (\id{Single\allowbreak Implementation}) &
Shifted-window \id{smallBall} bound (Lem.~\ref{lem:window-conc}), unary branch flags, DAG-to-\id{PivotStage}/\id{SingleFold} compilation \\
Sec.~\ref{sec:extensions}: Bounded, padding, locality &
\id{Schedules}, \id{DoorBMain}: \id{vote\_two\_region}, \id{fanout\_region}, \id{fanin\_region}, \id{padded\_high}, \id{blank\_half\_slack}, \id{padded\_low}, \id{padded\_density}, \id{weak\_sparsity} &
\id{vote\_two\_layers}, \id{vote\_two\_polylog} (\id{OnePass\allowbreak Construction}); \id{fanout\_polylog}, \id{fanin\_polylog} (\id{TwoPass\allowbreak Construction}) &
Two-pass compilers, partial/weight reductions, price separation (Prop.~\ref{prop:obstructions}), local oracles (Prop.~\ref{prop:local-oracles}), magnification \\
\bottomrule
\end{tabularx}
\end{table}

\paragraph{Kernel replay, AI-assisted provenance, and assurance boundary.}
As disclosed in Section~\ref{sec:scope}, the mathematical exploration, proof discovery, parameter tuning, Lean~4 formalization, adversarial auditing, and manuscript drafting were carried out via heavily AI-assisted exploration under human direction, supplemented by independent hostile mathematical and Lean~4 audits (\id{TC0C2\_3}, \id{TC0C5\_4}, and \id{P2L1}) and exact finite Python verification suites.
On macOS arm64, the patched snapshot passed a clean from-source build (\id{lake build MCSPThresholdLowerBounds}, exit~$0$ with zero warnings), strict individual elaboration of all 22 source files (\id{lean -DwarningAsError=true -DautoImplicit=false}), individual single-threaded kernel replay of all 22 modules (\id{LEAN\_NUM\_THREADS=1 leanchecker --verbose <Module>}, isolating the root module in a root-only search directory because Lean~4.36.0 treats a non-fresh target name as a module prefix), and a full fresh root replay (\id{LEAN\_NUM\_THREADS=1 leanchecker --verbose --fresh MCSPThresholdLowerBounds}, exit~$0$).
The external generator constructions~\citep{FK18,HHTT21}, the Fourier estimate in Lemma~\ref{lem:window-conc}, the compilation of circuits into restriction experiments, the cost bounds of Proposition~\ref{prop:compilers}, and the locality and magnification analysis of Section~\ref{sec:extensions} remain outside the Lean kernel.

\paragraph{Code availability.}
The Lean snapshot is included under \id{Lean4/} in the release bundle and \id{anc/} in the arXiv archive. Both include the 22 modules, toolchain and Lake files, and a guide to reproducing the checks. The public release is on GitHub.
\par\smallskip
\noindent{\small\url{https://github.com/Zollicoff/public-cs-math-results/tree/main/MCSP_Threshold_LowerBounds}}\par

\clearpage
\section{Discussion and Open Problems}
\label{sec:open}

Our results leave four concrete directions open:
\begin{enumerate}
  \item \textbf{Unrestricted sharing at depth four ($\THR^4$) and beyond with polylogarithmic YES cutoffs.}
  Candidate~V and Candidate~T allow unrestricted bottom sharing at three real layers by exploiting the fact that after pass~1 every surviving bottom gate is a literal, so expensive gates mark at most one coordinate each.
  Extending unlisted marking to four unrestricted real layers ($\THR^4$) without incurring incompatible exception-list dimensions (Remark~\ref{rem:list-barrier}) remains open.
  \item \textbf{Breaking the $2^{-d}$ / $2.75^{-d}$ depth-decay barrier.}
  In our full-table ($H_d$) and preliminary ($J_d$) schedules, wire excess decays faster than $\varphi^{-d}$ ($\varphi \approx 1.618$), whereas overcoming the almost-good code cost of \citet{CJW19} or the clocked $\classE$ kernel of Section~\ref{sec:magnification} requires a polylogarithmic-cutoff lower bound at unbounded paid depths with $\limsup_{d \to \infty} \lambda_d \varphi^d = \infty$ (and simultaneously navigating the local-oracle upper bounds of Section~\ref{sec:obstructions}).
  \item \textbf{Superlinear gate lower bounds for meta-complexity at depth three.}
  Converting physical wire lower bounds into matching \emph{gate} lower bounds for $\GapMCSP$ against shared $\THR^3$ or $\MAJ^4$ circuits (bridging the unit mismatch in \citealp[Theorem~1.7]{MMW19}) requires handling dense $\Theta(G^2)$ interlayer wiring.
  \item \textbf{Closing the remaining Lean~4 mechanization gap.}
  Formalizing the Forbes--Kelley / HHTT ordered ROBP generator, the $\sinc^2$ Fourier concentration bound of Lemma~\ref{lem:window-conc}, explicit affine-prefix mask ensembles over $\Bit^m$, and the syntactic DAG-to-experiment and bit-cost compilers in Lean~4 would discharge the construction hypotheses of \id{MCSPThresholdLowerBounds} completely inside the kernel.
\end{enumerate}

\section*{Disclosure of AI assistance}
This work relied extensively on AI assistance under human direction.
AI tools---including OpenAI's GPT-6.3~Astra and Google's Gemini~4~Neon---assisted with mathematical exploration, proof discovery, parameter tuning, Lean~4 formalization, adversarial auditing, and manuscript drafting and revision.
Section~\ref{sec:lean} describes the machine checks and explicitly identifies the arguments established in prose.
The authors take responsibility for the content.

\clearpage
\bibliographystyle{plainnat}
\bibliography{references}

\end{document}